\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[margin=30mm,headheight=16pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage{xcolor,booktabs,fancyhdr,titlesec}
\definecolor{ink}{HTML}{173457}
\definecolor{sea}{HTML}{00675F}
\usepackage[unicode,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Charged Bartnik data on arbitrary minimal two-spheres},pdfauthor={David Ganz},pdfcreator={},pdfproducer={}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\thesection}{.55em}{}
\titleformat{\subsection}{\large\sffamily\bfseries\color{sea}}{\thesubsection}{.55em}{}
\allowdisplaybreaks[1]
\newtheorem{proposition}{Proposition}[section]

\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{\vspace{-2em}\bfseries\color{ink}Charged Bartnik data on arbitrary\\minimal two-spheres}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For a minimal two-sphere of area $4\pi a^2$ with metric $\gamma$ and prescribed normal electric field $f$, put $X=(4\pi)^{-1}\int f\,dA_\gamma$. We characterize smooth divergence-free extensions with one asymptotically flat end, strictly outer minimizing boundary, no other closed minimal surfaces, vanishing relative second homology and scalar curvature at least twice the field energy density. The exact tests are $\lambda_1(-\Delta_\gamma+K_\gamma-|f|^2)\ge0$ and $|X|<a$. The ADM mass infimum is $(a^2+|X|^2)/(2a)$. Every larger mass occurs, and equality is rigid.

With sources we replace $|X|$ in the mass formula by the least magnitude of an intermediate flux compatible with both endpoint charges and a prescribed total variation. We give a sharp capacity comparison and prescribe full boundary traces for a related mean-convex extension problem.

A constrained Onofri argument deforms the metric and the charge profile together. A second deformation on all smooth sphere metrics preserves the area form and carries the normalized first eigenvalue of $-\alpha\Delta+K$ linearly to one, for any fixed $\alpha>0$. It yields charged asymptotically hyperbolic extensions at the closed spectral threshold.
\end{abstract}
\section{Which horizon data extend?}\label{sec:intro}
A minimal sphere in a time-symmetric initial data set can carry a prescribed intrinsic metric and a prescribed electric flux through each surface element. The total flux enters the charged Penrose inequality. The distribution of flux enters the stability operator. We ask whether there is an additional restriction on how these two kinds of data can be joined to an asymptotically flat end.

The extension problem considered here is an infimum over smooth exteriors, in the spirit of Bartnik's quasi-local mass \cite{Bartnik}. We specify the class exactly below. No static field equations or conditions on the curl of the electric field are imposed. A strictly outer minimizing boundary separates the problem from issues of choosing an enclosure. In particular, equality in a mass formula requires a separate geometric argument.

\subsection{The data and conventions}
Let $\gamma$ be \textbf{any} smooth metric on $S^2$, of area $4\pi a^2$, and prescribe the smooth outward normal electric field $f:S^2\to\mathbb R^\ell$ at a minimal boundary, with $\ell\ge1$. We allow any finite number of fields, with squared norms summed. Write
\[
 L_\gamma=-\Delta_\gamma+K_\gamma,\qquad
 X=(4\pi)^{-1}\int f\,dA_\gamma
\]
with Gaussian curvature $K$ and Laplacian $\Delta=\operatorname{div}\nabla$.

\textbf{Extension class.} Take a smooth complete connected oriented Riemannian three-manifold with a single asymptotically flat end, no other ends, boundary isometric to the prescribed sphere, and vanishing $H_2(M,\partial M;\mathbb Z)$. The boundary is strictly outer minimizing and minimal, with no other closed minimal surface. Use $g-\delta=O_2(r^{-1})$ in end coordinates, integrable scalar curvature, smooth fields $E_i=O_1(r^{-2})$ with integrable divergences $\rho_i$, and
\[
                       R_g\ge 2\sum_i|E_i|^2 .
\]
Each derivative in the decay notation costs one power of radius. Normals point towards infinity. No tangential component need be prescribed, and our examples have zero tangential component at the boundary.

\textbf{Theorem A.} A divergence-free extension exists exactly when
\[
 \lambda_1(L_\gamma-|f|^2)\ge0,\qquad |X|<a .
\]
Every mass above $(a^2+|X|^2)/(2a)$ is attained, and none below. Equality requires and is attained by the Reissner--Nordstr\"om exterior, with $\gamma$ round and $f=X/a^2$. If only $X$ is prescribed and $\lambda_1(L_\gamma)>0$, the precise restrictions are
\[
 |X|<a,\qquad
 |X|\le (4\pi)^{-1}\int v^{-2}\,dA_\gamma,\qquad L_\gamma v=v^{-3},\quad v>0 .
\]
If $\lambda_1(L_\gamma)=0$ only zero is possible, and if it is negative none is possible.

In this statement the normal field consists of the functions $f_i=\langle E_i,\nu\rangle$. We write $|E|^2=\sum_i |E_i|^2$ for the sum of squared norms. The model with several fields has metric
\[
 \frac{dr^2}{(1-a/r)(1-|X|^2/(ar))}+r^2\sigma,
 \qquad E_i=\frac{X_i}{r^2}\nu ,
\]
where $\sigma$ is unit round. The horizon is included using distance from $r=a$. For $X=0$ this is the Schwarzschild exterior. We use the convention
\[
 m_{\rm ADM}=\lim_{r\to\infty}\frac{1}{16\pi}
 \int_{|x|=r}(\partial_jg_{ij}-\partial_i g_{jj})
 \frac{x^i}{r}\,dA_{\rm Eucl}.
\]
All fluxes have factor $1/(4\pi)$. The boundary normal is opposite to the outward normal of the exterior as a manifold with boundary. Strict outer minimization means that each bounded enlargement of positive volume of the filled initial region has strictly greater perimeter, with sets identified up to null sets. One may attach a smooth cap to define enlargements. All integral comparisons take place outside the cap.

\subsection{Allowing charge density}
\textbf{Theorem B.} Allow sources, prescribing the vector of end fluxes $Y$ divided by $4\pi$, and $D=(4\pi)^{-1}\int\tau(\rho)\,dV$ for any finite sublinear function $\tau$ strictly positive off zero, possibly asymmetric. Assume $D\ge\tau(Y-X)$ and let $B$ minimize Euclidean norm in the compact convex set
\[
 \{b : \tau(b-X)+\tau(Y-b)\le D\}.
\]
The precise further conditions are
\[
 \lambda_1(L_\gamma-|f|^2)\ge0,\qquad |B|<a .
\]
For these data the mass infimum is $(a^2+|B|^2)/(2a)$. Every larger mass occurs, even with sources of compact support and harmonic capacity below any given positive bound. Equality occurs only for the model in Theorem A, with $D=0$ and $X=Y$. If $D<\tau(Y-X)$ no extension exists. There is no pointwise cost on divergence in the scalar inequality.

The letter $B$ always denotes a flux vector in the minimal-boundary results. In the separate discussion of positive mean curvature it is reused for a second fundamental form. The function $\tau$ is subadditive and positively homogeneous. It is continuous and equivalent in size to a Euclidean norm since it is finite and strictly positive on the unit sphere. For a single electric field and $\tau(s)=|s|$, the replacement charge magnitude in Theorem B is
\[
                  q=\max\{0,(|X+Y|-D)/2\}.
\]
For instance one can have $X=Y\ne 0$ and $q=0$. In this case the sharp infimum drops to the uncharged one and is not attained.

\subsection{The role of the two paths}

The first sphere path in this paper preserves flux. It joins two variables, the intrinsic metric and a normal field. Fixing the metric prematurely would forbid some of the charges that are accessible at other metrics of the same area. We work with a convex set of triples and a nonlinear flux constraint. A minimizing sequence at the boundary of a path component can lose energy under weak convergence. A multiplier argument for the weak limit and a final segment to a round solution give a path without assuming that the original energy minimum is attained.

The second path preserves a prescribed lower bound for the normalized first curvature eigenvalue. Its construction is independent of the source budget. With $g$ any sphere metric and $\alpha>0$, define
\[
 \Lambda_\alpha(g)=\frac{|S^2|_g}{4\pi}\lambda_1(-\alpha\Delta_g+K_g).
\]
We obtain a strong deformation to roundness for which $\Lambda_\alpha$ is affine in the deformation parameter, including when the initial eigenvalue is negative. This path keeps a spatially constant normal profile constant in the charged application. The first path allows a nonconstant profile and preserves only its integral. These are distinct constraints even in the absence of sources.

\subsection{Context}

Huisken and Ilmanen \cite{HI} and Bray \cite{Bray} proved the Riemannian Penrose inequality by different methods. We use the connected weak inverse mean curvature flow and its integrated Geroch inequality. The electric term in the charged mass estimate has a long history, including the argument of Jang \cite{Jang} and the analysis of charged matter by McCormick \cite{McC}. In the absence of exterior charge the Riemannian Penrose inequality with charge is also known for multiple black holes under the assumptions of Khuri, Weinstein and Yamada \cite{KWY}. Connectivity is important to our proof. For related quasi-local inequalities see Chen and McCormick \cite{ChenMcC}. In \cite{Ganz}, the author treats a pointwise divergence cost and fixed enclosing area and total charge. Here the scalar inequality has no divergence cost, the total variation is prescribed separately, and the boundary metric and normal field are fixed in Theorems A and B. In particular the rapid charge changes used below would have to be reconsidered with a positive pointwise cost.

Mantoulidis and Schoen \cite{MS} gave an extension construction for minimal spheres of positive first curvature eigenvalue. Chau and Martens \cite{CM} treated the degenerate case. Alaee, Cabrera Pacheco and Cederbaum \cite[Theorem 5.1]{ACC} worked with charged horizons under a strict lower bound along a path of metrics. Their discussion after Corollary 5.1 identifies the loss that can occur on fixing the area along that path. Theorems A and B include nonconstant charge profiles and the boundary of the spectral condition. In the constant case our second path gives the stronger monotone deformation. Cabrera Pacheco, Cederbaum and McCormick \cite{CCM} and Cabrera Pacheco, Cederbaum, Gehring and Pe\~nuela Diaz \cite{CCGP} developed extension constructions with negative cosmological constant. We give a threshold result in that setting for a constant normal field. We claim no general asymptotically hyperbolic lower bound.

The normal lapse in a long collar comes from a positive eigenfunction as in \cite{MS,ACC,CM}. Moving a nonconstant normal profile requires an additional tangential field. Its equation accounts for the whole charge budget. A short initial collar provides a different construction for positive mean curvature with prescribed second fundamental form and full electric trace. For a recent uncharged upper bound with positive mean curvature see Chau and Han \cite{CH}. Our proof also gives an exact result for round constant-mean-curvature data under a condition on the exterior radial speed.

The capacity estimate uses the method of Bray and Miao \cite{BM} and incorporates the effective charge of Theorem B. It applies to each $1<p<3$. For related estimates via monotonic quantities of $p$-harmonic functions see Hirsch, Miao and Tam \cite{HMT}. The capacity and mass can be prescribed jointly over the whole open rectangle of strict inequalities if the boundary shape and the profile are left free. When the shape and profile are fixed we prove only a small-capacity assertion in addition to the mass range.

\subsection{Organization}

Sections~\ref{sec:comparison}--\ref{sec:rigid} prove the lower bounds and rigidity. Sections~\ref{sec:convex}--\ref{sec:collar} give the charged path and prove attainability in Theorems A and B. Section~\ref{sec:examples} analyzes the optimal charge for a fixed metric. Sections~\ref{sec:rectangle} and \ref{sec:trace} give the joint range and the positive mean curvature results. The remaining sections establish the spectral deformation and its hyperbolic application. Equation tags carry a letter distinguishing the corresponding argument.
\begingroup
\small
\tableofcontents
\endgroup
\section{Effective charge and the lower bound}\label{sec:comparison}
For this comparison we need only the area and the total charge at the inner boundary. Write $\Sigma$ for that boundary. We keep all the geometric hypotheses of Theorem B. Let $m=m_{\rm ADM}$, and put
\[
 \mathcal L=\{z\in\mathbb R^\ell:\tau(z-X)+\tau(Y-z)\le D\},
 \qquad q=|B|.
\]
Here and below the formulas involving $B$ are used only when $\mathcal L$ is nonempty. The notation $\tau(\rho)$ uses the ordered vector of divergences. At a nonsmooth enclosure, flux is integrated on the reduced boundary with the measure-theoretic normal pointing out of the enclosed region.
\subsection{A projection argument}
Fix $1<p<3$ for the capacity comparison. For $D\ge\tau(Y-X)$ the set is nonempty, compact and convex and the minimizer is unique. For one field and $\tau=|\cdot|$, the interval has center $(X+Y)/2$ and radius $D/2$. Set
\[
 \begin{aligned}
 m_*&=\frac{a^2+q^2}{2a},\qquad
 F_*(r)=(1-a/r)(1-q^2/(ar)),\\
 b&=2/(p-1),\qquad
 I_*=\int_a^\infty\frac{r^{-b}}{\sqrt{F_*(r)}}\,dr,\qquad
 C_*=I_*^{1-p}.
 \end{aligned}
\]

The resistance integral is understood only after establishing $q\le a$. At $q=a$ we allow the value $+\infty$.

Gauss--Green and sublinearity give $D\ge\tau(Y-X)$. On every enclosing surface homologous to the horizon the normalized flux $Z$ belongs to $\mathcal L$, since the two summands are bounded by the contributions to $D$ inside and outside that surface. In particular
\[
                           B\cdot(Z-B)\ge0 .                           \tag{Q.1}
\]
Indeed the segment from $B$ to $Z$ is in $\mathcal L$. The right derivative at its initial point of the squared norm is nonnegative. To see explicitly why no sign condition on the source entered, let $\Omega$ denote the bounded region between the two surfaces. In the two flux equations
\[
  Z-X=\frac1{4\pi}\int_\Omega \rho\,dV,\qquad
  Y-Z=\frac1{4\pi}\int_{M\setminus\Omega}\rho\,dV
\]
the second follows by subtracting the first from the full exterior identity. In that identity the outer limit exists by integrability of the divergences, using large coordinate spheres. For a finite positive measure the inequality $\tau(\int u)\le\int\tau(u)$ follows by approximation by simple functions and Lipschitz continuity. Apply it separately inside and outside. The two estimates add to precisely the budget $D$, even for a nonsymmetric cost.

At the horizon stability with test function one and the Gauss equation give
$\int_\Sigma (R+|\mathrm{II}|^2)\le8\pi$. One-sided stability suffices by outer minimization. Cauchy--Schwarz and the curvature assumption give $|X|\le a$.

\subsection{The geometric comparison}

Use the weak inverse mean curvature flow of Huisken and Ilmanen \cite{HI} starting at $\Sigma$. We specify the inputs to distinguish weak-flow estimates from smooth identities. Its proper locally Lipschitz time function $t$ is zero at the boundary. The sets expand from the strictly minimizing hull, which here equals the initial region. For almost every $t>0$ the leaves have area $4\pi r^2$ with $r=a e^{t/2}$, and weak mean curvature $H=|\nabla t|$ almost everywhere on the leaf. They are connected by the hypothesis on relative homology, as in \cite[Proposition 1]{BM}. Write $\Sigma_r$ for such a leaf and use the same $r$ for the spatial function $a e^{t/2}$. Its Hawking mass
\[
                   m_H(r)=\frac r2\left(1-\frac1{16\pi}
                                      \int_{\Sigma_r} H^2\,dA\right)
\]
starts at $a/2$ and has limiting value at most the ADM mass. The weak Geroch inequality \cite[(5.24)]{HI}, as used in \cite[(3.7)]{McC}, gives
\[
 m_H(v)-m_H(u)\ge
       \int_u^v\frac1{16\pi}\int_{\Sigma_r} R\,dA\,dr
                      \qquad(a\le u<v).
\]
Here $dt=2\,dr/r$ and one may use almost every pair of positive times along with the initial surface. We need no regular foliation through jumps. The asymptotic estimate is \cite[Lemma 7.4]{HI}. The decay $O_2(r^{-1})$ bounds the Ricci tensor by $O(r^{-3})$ there. The coordinate spheres far out give barriers, and capping the initial region allows the use of a compact initial set. Strict outer minimization precludes a jump at time zero. Only the exterior curvature enters the flow integrals.

For the coefficient in this estimate it is useful to check the smooth calculation. On a smooth interval put $J=\int_{\Sigma_r}H^2\,dA$. The normal speed is $1/H$ in the time variable $t$, with area derivative $dA$. The first variation gives
\begin{align*}
 J' &=\int_{\Sigma_r}
 \big[-2H\Delta_{\Sigma_r}(1/H)-2|\mathrm{II}|^2
            -2\operatorname{Ric}(\nu,\nu)+H^2\big]\,dA\\
 &=\int_{\Sigma_r}
 \big[2K-R-|\mathrm{II}|^2-2|\nabla_{\Sigma_r}\log H|^2\big]\,dA .
\end{align*}
Here the prime denotes $d/dt$. Since the leaf is connected, $\int 2K\le 8\pi$. Decompose $|\mathrm{II}|^2=H^2/2+|\mathrm{II}^{\circ}|^2$ and differentiate $m_H$. Converting to $r$ gives
\[
 \frac{d m_H}{dr}\ge\frac1{16\pi}\int_{\Sigma_r}
 \left(R+|\mathrm{II}^{\circ}|^2+2|\nabla_{\Sigma_r}\log H|^2\right)dA.
\]
The integrated inequality in the previous paragraph uses the weak theorem, so this calculation imposes no smoothness of the actual flow.

\subsection{Field errors retained by the inequality}

Put $h(r)=m_H(r)+q^2/(2r)-m_*$. For a nondecreasing representative we have $h(a)=0$, $h\le m-m_*$ and
\[
 h(v)-h(u)\ge\frac1{16\pi}\int_u^v\int_{\Sigma_r}
          \left(R-2|E|^2+2|E-B\nu/r^2|^2\right)\,dA\,dr.               \tag{Q.2}
\]
Indeed the integrated square is $\int |E|^2-4\pi q^2/r^2-8\pi B\cdot(Z-B)/r^2$ by expansion. Equation (Q.1) gives the claim. On almost every leaf,
\[
          \frac1{4\pi r^2}\int_{\Sigma_r} |\nabla r|^2\,dA
                    =F_*(r)-2h(r)/r=:F(r)\ge0,                       \tag{Q.3}
\]
since $|\nabla r|=rH/2$ almost everywhere on the leaf. We already have $q\le |X|\le a$.

\section{Capacity and exclusion of extremality}\label{sec:capacity}
The condition $q<a$ is strict even with sources. We deduce it from a comparison in which a double root would force vanishing capacity.
Take the ordinary ADM mass $m$. For a fixed $1<p<3$ take
\[
 C_p=\frac1{4\pi}\inf_v\int_M|\nabla v|^p\,dV,\qquad
 v|_\Sigma=0,\qquad v\to1\ \text{at infinity}.
\]
Use continuous locally Sobolev competitors of finite energy up to the boundary and uniform end limit. Truncation with arbitrarily small rescaling near the endpoint values permits the equivalent convention of constant collars at both ends. This capacity is finite and positive. For positivity, after truncation use the homogeneous Sobolev inequality on $1-v$ and a local trace inequality on the fixed boundary. The global inequality follows by the Euclidean inequality on the end and a compact Poincar\'e estimate, controlling the constant on a fixed end annulus by integration on rays from infinity with H\"older's inequality and $\int_1^\infty r^{-2/(p-1)}dr<\infty$.

\subsection{Model resistance}
The coarea argument of Bray and Miao \cite{BM} gives the following sharpened resistance comparison, with $I=C_p^{-1/(p-1)}$:
\[
                       I\ge\int_a^\infty r^{-b} F(r)^{-1/2}\,dr .     \tag{Q.4}
\]
Indeed for a Lipschitz function $f$ changing from zero to one on a compact subinterval of $(a,\infty)$, coarea and the power mean inequality give
\[
 \frac1{4\pi}\int_M |\nabla f(r)|^p\,dV
 \le \int_a^\infty |f'(r)|^p r^2 F(r)^{(p-1)/2}\,dr.
\]
Use $f'$ proportional to the truncation from above of $r^{-b}/\sqrt F$ on the interval, normalized to have integral one. If the truncated function has integral $J$, the right side is at most $J^{1-p}$. Passing to the limit proves (Q.4). More explicitly let $A(r)=r^2F(r)^{(p-1)/2}$, and take $g$ to be the indicated truncation on a finite interval. Then $A g^{p-1}\le1$ even on the zero set of $F$, and $\int A (g/J)^p\le J^{1-p}$ with $J=\int g$. As intervals exhaust $(a,\infty)$ and truncations grow, monotone convergence gives the claim. The coarea estimate used the exponent $p-1$ on $|\nabla r|$ averaged over a leaf, strictly between zero and two. The part where $\nabla r=0$ contributes nothing to this trial energy.

The resistance is finite, so $q=a$ is impossible by the divergence for the double root of $F_*$. In particular $I\ge I_*$.

For the harmonic capacity this yields the explicit estimate
\[
 C_2\le
 \begin{cases}
 q/(2\operatorname{artanh}(q/a)),& q>0,\\
 a/2,&q=0.
 \end{cases}
\]
Indeed $u=\sqrt{1-a/r}$ makes $I_*$ equal to
\[
 \frac2a\int_0^1
 \left(1-\frac{q^2}{a^2}+\frac{q^2}{a^2}u^2\right)^{-1/2}du ,
\]
which gives this expression by the inverse hyperbolic sine formula.

\subsection{A localized consequence}

Convexity of the inverse square root gives
\[
 I-I_*\ge \int_a^\infty r^{-b-1} F_*^{-3/2} h(r)\,dr .
\]
Thus for every $v>a$ at a continuity point of $h$,
\[
 h(v)\le\min\left\{m-m_*,\
      \frac{I-I_*}{\int_v^\infty r^{-b-1}F_*^{-3/2}\,dr}\right\}.      \tag{Q.5}
\]
In combination with (Q.2), near-maximal capacity controls the integrated field error and scalar curvature surplus on every fixed initial range of flow radii, even if ADM mass is unbounded. This is a statement in the measure $dA\,dr$ on the leaves. It does not estimate volumes hidden by jumps. The examples below allow mass to diverge while capacity approaches its maximum.

\begin{corollary}
For almost every $v>a$,
\[
 \int_a^v\frac{|Z(r)-B|^2}{r^2}\,dr
 \le 2\min\left\{m-m_*,
  \frac{I-I_*}{\int_v^\infty r^{-b-1} F_*^{-3/2}\,dr}\right\}.
\]
\end{corollary}

\begin{proof}
On each good leaf, Cauchy--Schwarz gives
\[
 4\pi r^{-2}|Z-B|^2\le\int_{\Sigma_r}|E-B\nu/r^2|^2\,dA .
\]
Apply (Q.2) from $a$ to $v$ and then (Q.5).
\end{proof}

Thus even if cancellation is possible at some radius, persisting at a flux far from the least-norm point for a set of radii of positive length has a definite price in mass and in resistance. The estimate uses the Euclidean norm coming from the pointwise scalar inequality, regardless of how variation is measured.

\section{Equality at either endpoint}\label{sec:rigid}
\subsection{Mass equality}

If $m=m_*$ then (Q.2) and monotonicity force $Z=B$ for almost every radius. Sending radii to the two endpoints gives $X=Y=B$ by integrability of the divergences and exhaustion, since there is no initial jump. More explicitly, the region between the initial surface and a leaf shrinks in measure to zero as the initial time is approached, by the strictly minimizing hull property. If $B\ne0$ then $D=0$, as otherwise nearby points toward zero would lie in $\mathcal L$. The fields are therefore divergence free. Apply charged Penrose rigidity \cite[Theorem 3.1]{McC} to the single field $B\cdot E/q$ of charge $q$. Equality gives the model, whose scalar curvature saturates the bound for that field, so all perpendicular components vanish. If $B=0$, uncharged Penrose rigidity \cite{HI} gives Schwarzschild, forcing $E=0$ as well.

\subsection{Resistance equality}

Suppose instead $I=I_*$. Then $h=0$ almost everywhere and (Q.2) is saturated. We show directly how to remove possible singular leaves in this equality argument. Put
\[
                  U=I_*^{-1}\int_a^{r}\frac{s^{-b}}{\sqrt{F_*(s)}}\,ds .
\]
The functions obtained by restricting the integrand to compact exhausting intervals and renormalizing converge uniformly and in gradient $L^p$ to $U$. The latter follows by the coarea estimate applied to derivative differences, since the integral of the $p$th power of the unnormalized derivative against the weight $r^2F_*^{(p-1)/2}$ is $I_*$. Thus $U$ realizes the infimum by equality of the bounds, and is weakly $p$-harmonic in the interior. It is locally $C^{1,\alpha}$ by interior regularity \cite{Tolksdorf} and strictly between zero and one there by the strong maximum principle. In particular $r>a$ in the interior. To justify the strong maximum principle here one may use the local Harnack inequality on nonnegative weakly $p$-harmonic functions, first for $U$ and then for $1-U$. Alternatively, the upper endpoint is excluded by properness and finiteness of $r$ on compact sets. For the lower endpoint one can use comparison on small annuli. In geodesic normal coordinates about an interior point with $U>0$, a sufficiently high positive inverse power of the distance, minus its value at the outer radius, is a $p$-subsolution on any concentric annulus within a sufficiently small ball. Indeed for distance $s$, the sign for $s^{-j}$ is that of $(p-1)(j+1)-s\Delta s$, positive for large $j$. Scale the barrier to lie below $U$ on an inner sphere of positivity and compare using the positive part of the difference as a test. Positivity propagates throughout the ball and hence along compact paths in the interior by a uniform small radius.

Equality in the strict power mean inequality gives $|\nabla r|=\sqrt{F_*}$ almost everywhere on almost every leaf. By coarea, at almost every interior point either $\nabla U=0$ or
\[
                         |\nabla U|=r^{-b}/I_*.
\]
Both functions in this alternative are continuous, and $r^{-b}/I_*$ is strictly positive in the interior. Connectedness and nonconstancy exclude the zero alternative everywhere. The equation is now locally uniformly elliptic and gives smoothness by bootstrapping. Thus $r$ is a smooth submersion, $|\nabla r|=\sqrt{F_*}$ everywhere and all levels form a smooth foliation. Properness and flow along the normal give a product on $a<r<\infty$. The mean curvature identity and equality in (Q.2) extend by continuity to every level:
\[
         H=2\sqrt{F_*}/r,\qquad R=2q^2/r^4,\qquad E=B\nu/r^2.
\]
The unit normals are geodesic since $|\nabla r|$ is constant on each level. With $K$ the intrinsic Gaussian curvature the scalar curvature formula is
\[
        R=2K-|\mathrm{II}|^2-H^2-2\partial_\nu H .
\]
Substituting gives $2K=2/r^2+|\mathrm{II}^{\circ}|^2$. For this substitution use $H^2=4F_*/r^2$, $\partial_\nu H=F_*'/r-2F_*/r^2$ and
\[
 F_*(r)+r F_*'(r)=1-q^2/r^2 .
\]
Gauss--Bonnet and the leaf areas force total umbilicity and roundness. The normal variation formula then makes the induced metrics $r^2$ times one fixed unit round metric. This gives the model on the interior and up to the boundary by metric completion in radial distance coordinates. In particular $D=0$. Conversely the model gives both equalities by the radial formulas of Section~\ref{sec:rectangle}.

\section{Convex variables for charged stability}\label{sec:convex}

On the unit round sphere $(S^2,\sigma)$ write $\int$ for normalized integration, so $\int1=1$. In Sections~\ref{sec:convex}--\ref{sec:paths} unmarked derivatives and norms refer to $\sigma$. Use the convex set $\mathcal F$ of triples
\[
 w,d\in H^1,\quad m\in L^2,\quad
 \mu=1-\Delta(w+d)\ \ge\ |\nabla d|^2+m^2
 \tag{A.1}
\]
in the distributional sense. Here $m$ is a scalar profile variable. Constants may be added to $w,d$ freely. Define
\[
 C=\frac{\int m e^w}{\|e^w\|_2},\qquad
 I=\tfrac12\int|\nabla w|^2+\int w-\tfrac12\log\int e^{2w}.
\]
Always $C\le1$. For smooth triples normalized by $\int e^{2w}=1$, (A.1) means that $e^d$ is a positive supersolution for $L_g-F^2$ with $g=e^{2w}\sigma$ and $F=m e^{-w}$. The average flux of $F$ in $g$ is $C$. A positive supersolution gives nonnegative first eigenvalue by testing against the positive ground state. Conversely a nonnegative first eigenvalue gives such a triple by taking its positive eigenfunction. These observations follow from $K_g=e^{-2w}(1-\Delta w)$.

\subsection{Weak limits and smooth approximation}

The set is weakly closed by testing against nonnegative functions. Every triple is a strong limit of smooth triples by averaging simultaneous rotations against smooth approximate identities and applying Jensen's inequality. Under weak convergence, the exponentials $e^{k w}$ converge strongly in each finite $L^p$ for fixed real $k$, by compact Sobolev embedding into finite powers and Moser--Trudinger uniform integrability \cite{CG,Moser,Onofri,Aubin}. The same holds for $d$. Thus $C$ is weakly continuous. Along segments between bounded triples of these spaces the first two ordinary derivatives of $C$ and $I$ are uniformly bounded, by H\"older's inequality, the same exponential estimates and Jensen's lower bound on the denominator.

Here are the compactness and differentiability details used later. The Moser--Trudinger bound and the elementary inequality
\[
 t|u-\bar u|\le \epsilon (u-\bar u)^2+t^2/(4\epsilon)
\]
give, for every fixed $t$, a uniform integral bound for $e^{t|u|}$ on bounded subsets of $H^1$ by choosing $\epsilon$ according to the bound on the Dirichlet norm. Here $\bar u=\int u$. Rellich compactness gives convergence in measure along weakly convergent sequences. Applying the exponential bound also with any larger exponent supplies uniform integrability. In particular polynomials in the functions can multiply these exponentials without affecting strong convergence in any fixed finite power. For the derivative of $C$, a factor $m$ or a profile variation occurs only linearly. Pair it in $L^2$ with the strongly convergent factors.

More precisely, with $J(w)=\frac12\log\int e^{2w}$ and a direction $(h,k,l)$, write
\[
 D J(w)[h]=\frac{\int e^{2w}h}{\int e^{2w}}.
\]
Then
\[
 C'[h,k,l]=e^{-J(w)}\int e^w(l+mh)-C\,DJ(w)[h].
\]
The second derivative has the same kind of terms with at most two factors of $h$ and at most one profile factor. The derivatives of $I$ add only the Dirichlet quadratic form and a linear functional. This proves the asserted bounds also when endpoints of a segment vary jointly in bounded sets.

For the smoothing assertion use the same smooth probability kernel on $\mathrm{SO}(3)$ for all three components. The round Laplacian commutes with pullback by each rotation. In differentiating the averaged $d$, rotate its gradients back to the tangent space at the evaluation point before taking the average. Jensen's inequality then applies in that single tangent space and also to $m^2$. The convolution of the nonnegative distributional error remains nonnegative. Strong convergence follows from continuity of the rotation representation in the stated norms. These arguments also apply to the exponential convex constraint used later.

\subsection{Two properties of the flux functional}
We establish the following two facts.
\begin{itemize}
\item For $0<x<1$, every smooth triple with $C=x$ has a segment to another smooth triple in $\mathcal F$ along which $C$ has strictly positive initial derivative. \item Every smooth triple with $C>x$ can be joined through smooth triples with $C>x$ to round data with $C=1$. Paths may be taken piecewise smooth with finitely many pieces.

\end{itemize}
\section{A constrained stationarity lemma}\label{sec:station}

Suppose $C>0$, $\int e^{2w}=1$, and for some $b,c\ge0$ not both zero,
\[
              (c C'-b I')[\widetilde T-T]\le0
              \quad(\widetilde T\in\mathcal F),\qquad T=(w,d,m).
              \tag{A.2}
\]
Then $w$ is smooth and $g=e^{2w}\sigma$ is round. If $c>0$ then also $C=1$.

\subsection{Lifting the variational inequality}

To prove this, write the linear functional as $\langle P,w'\rangle+\int Rm'$ where
\[
 P=c(m e^w-Ce^{2w})+b(e^{2w}-1+\Delta w),\qquad R=c e^w .
\]
The distribution $P$ has mean zero and belongs to $H^{-1}$. Solve $-\Delta\eta=P$ with mean zero. The triple maximizes the linear functional. In variables $d,m,\nu=\mu-|\nabla d|^2-m^2\ge0$ its value is
\[
       J=\int\eta\,d\mu-\int\nabla\eta\cdot\nabla d+\int Rm,\qquad
       \mu=(|\nabla d|^2+m^2)\,d\omega+\nu ,
\]
where $d\omega$ is normalized round area. The constraints are $\mu(S^2)=1$ and $\mu\in H^{-1}$, since one can recover $w+d$ up to a constant. Positive distributions here are measures. For every $0\le\xi\le\mu$, the estimate $\int|h|\,d\xi\le\|\mu\|_{H^{-1}}\|h\|_{H^1}$ for smooth $h$ extends the restriction map continuously to $H^1\to L^1(\xi)$. It preserves positivity by positive smoothing, and commutes with Lipschitz truncations by approximation. This supplies all pairings with these measures.

Conversely, given $d,m,\nu$ satisfying these conditions, solve
\[
 -\Delta u=\mu-1,\qquad \int u=0,
\]
in $H^1$ and put $w=u-d$ up to addition of a constant. The functional is independent of this constant. This verifies that the coordinates used for variations lose no constraints. To be precise about restrictions to measures, for smooth $h$ use the smooth approximations $(h^2+\varepsilon^2)^{1/2}$ to $|h|$ to justify the duality bound above. A smooth sequence converging in $H^1$ is then Cauchy in $L^1(\xi)$. If a Lipschitz scalar function is applied to the sequence, the composed functions are bounded in $H^1$ and converge to the composition in unweighted $L^2$. Their weak $H^1$ limit is therefore the composition. For each smooth input, composition commutes with restriction by approximating the scalar function by smooth functions with uniformly bounded Lipschitz constants. Now use weak continuity of restriction and strong convergence of the compositions in $L^1(\xi)$. This also shows that the restriction agrees with ordinary values for absolutely continuous $\xi$.

Normalize variations of $d,m,\nu$ by dividing the first two by $\sqrt N$ and the last by $N$, where $N$ is the varied total mass of $\mu$. The resulting derivative is the unnormalized derivative of $J-kN$ at the original data, with
\[
 k=\int\eta\,d\mu-\tfrac12\int\nabla\eta\cdot\nabla d+\tfrac12\int Rm .
\]
Indeed the normalized functional for varied variables is
\[
 N^{-1}\int\eta\,d\mu_{\rm var}
 +N^{-1/2}\left(-\int\nabla\eta\cdot\nabla d_{\rm var}
                        +\int Rm_{\rm var}\right).
\]
The terms from differentiating the powers of $N$ give exactly $-k\,\dot N$. If $N$ is initially one, it is positive for all sufficiently small variations below. Adding any smooth nonnegative density to $\nu$ infinitesimally, then varying $\nu$ by multiples of itself in both directions, gives
\[
 z=k-\eta\ge0,\qquad \int z\,d\nu=0 .
\]
Smooth two-sided variations of $m,d$ give
\[
 2zm=R,\qquad
 \int(2z\nabla d-\nabla z)\cdot\nabla h=0.                   \tag{A.3}
\]
Indeed cross terms in the varied measure are $L^2$, and the variation $h=d$ is also allowed by scaling, since $|\nabla d|^2\,d\omega\le\mu$. In particular $\int z|\nabla d|^2<\infty$.

\subsection{The weighted test}

Here are details that exclude a singular solution of (A.3). One may test with $h=\log(z+\epsilon)$ for $\epsilon>0$. For justification take symmetric smooth rotational averages $S_j$ tending to the identity, and use $h_j=S_j\log(S_jz+\epsilon)$. These converge strongly in $H^1$ by the bounded derivative of the shifted logarithm on the nonnegative axis. Also
\[
 \int z|\nabla h_j|^2
 \le \int (S_jz)\frac{|\nabla S_jz|^2}{(S_jz+\epsilon)^2}
 \le \epsilon^{-1}\int|\nabla z|^2
\]
by Jensen and symmetry. Thus gradients converge weakly in $L^2(z\,d\omega)$ by the strong unweighted convergence and this bound. Letting $\epsilon\downarrow0$ in (A.3) yields
\[
 \int_{\{z>0\}}|\nabla z|^2/z
 =2\int\nabla d\cdot\nabla z
 =4\int z|\nabla d|^2 ,
\]
by monotone convergence, dominated convergence and the test $h=d$. The gradient vanishes almost everywhere on the zero set of $z$. Completing the square gives $\nabla z=2z\nabla d$. Hence $z=A e^{2d}$ for a constant $A\ge0$, since $z e^{-2d}$ has weak gradient zero by truncation and exponential integrability (the factors have derivatives in every $L^p$ with $1<p<2$ and belong to all finite powers).

For clarity about the limiting weighted space, one can identify any weak limit of the gradients on $\{z\le j\}$ by strong unweighted convergence, then let $j\to\infty$. In the logarithm test the integral paired with $\nabla d$ is
\[
 2\int\frac{z}{z+\epsilon}\nabla d\cdot\nabla z,
\]
dominated in absolute value by an integrable function. After taking the limit, the square which vanishes is the integral over $\{z>0\}$ of
\[
 \left|\frac{\nabla z}{\sqrt z}-2\sqrt z\,\nabla d\right|^2 .
\]
This gives the asserted relation even if the original multiplier vanishes on a set of positive area.

\subsection{Regularity through the multiplier equation}

If $A=0$, (A.3) gives $c=0$ and $P=0$ gives $1-\Delta w=e^{2w}$, hence smooth round data by elliptic regularity. If $A>0$, then $c>0$ by $C>0$ and (A.3). Also $\nu=0$. Indeed truncate $d$ to $[-j,j]$ and clip $z$ between $A e^{-2j}$ and $A e^{2j}$. The two truncations still satisfy the exponential identity in $H^1$ and hence after restriction to $\nu$ by the Lipschitz property. As $d$ has finite restriction almost everywhere, $z$ is strictly positive there, proving the assertion.

Now $m=c e^w/(2z)$ belongs to all finite powers. By $\Delta z=P$ and (A.1),
\[
 -\Delta(z+b d)= b|\nabla d|^2+G,\qquad
 G=b m^2-c(m e^w-Ce^{2w})-b e^{2w}.
\]
Define $T_0(s)=\int_{-\infty}^s e^r\sqrt{2A e^{2r}+b}\,dr$. Then
\[
 -\Delta T_0(d)=\frac{e^d}{\sqrt{2z+b}}G .
\]
Indeed test the preceding equation against a smooth function times $e^d/\sqrt{2z+b}$, a bounded Lipschitz function of $d$, using uniformly bounded smooth approximation converging in $H^1$ and almost everywhere. The derivative of this factor times $2z+b$ is $b$ times the factor, cancelling the gradient term. The new gradient belongs to $L^2$ since $T_0'(d)\le C_0(1+z)$ and $2z\nabla d=\nabla z$. In detail, truncating $d$ first gives uniform $H^1$ bounds for the transformed function, from the displayed gradient estimate and exponential integrability. The weak limit agrees almost everywhere with $T_0(d)$. The transformed right side lies in every finite $L^p$, by the same integrability and $m=c e^w/(2z)$. Thus $T_0(d)$ is $C^1$ by elliptic estimates \cite[Chapters 6 and 9]{GT} in smooth coordinate charts. It cannot vanish since its reciprocal belongs to all finite powers by the exponential bounds, impossible at a zero of a Lipschitz function on a surface. This gives $d\in W^{2,p}$ for every finite $p>1$, then the same for $w$ by (A.1) with $\nu=0$. Bootstrapping yields smoothness.

Put $v=\sqrt{2z/c}$. Returning to $g$, we have the two equations
\[
 K_g=v^{-4}+\Delta_g v/v,\qquad
 bK_g=b-c C+c(v^{-2}-\tfrac12\Delta_g v^2).                   \tag{A.4}
\]
The first follows from (A.1) with equality and $m e^{-w}=v^{-2}$. The second is $\Delta z=P$.

\subsection{Rigidity in (A.4)}

In this calculation all derivatives, integrals and norms are for $g$. Set
\[
 A_0=b+c v^2,\qquad h=cv/A_0,\qquad
 P_0=\frac{(b-cC)v+c/v-b/v^3}{A_0},
\]
\[
 q=|\nabla v|^2,\qquad T=\nabla^2 v-\tfrac12\Delta v\,g.
\]
Thus $\Delta v=P_0-h q$. With primes denoting derivatives in $v$, the identity $\operatorname{div}T=\frac12\nabla\Delta v+K\nabla v$ gives
\[
 \operatorname{div}(\sqrt{A_0}\,T)
 =\sqrt{A_0}\left(U-\frac{3bc}{2A_0^2}q\right)\nabla v,\qquad
 U=v^{-4}+P_0/v+(P_0'-hP_0)/2 .
\]
Here the terms involving $T\nabla v$ cancel, and $-h/v+(h^2-h')/2=-3bc/(2A_0^2)$. Integrate against $\nabla v$ and add the integral of the divergence of $-\sqrt{A_0}\,k q\nabla v$, with $k=3b/(4v A_0)$. Using $\nabla q=2T\nabla v+(\Delta v)\nabla v$ gives
\[
 0=\int\sqrt{A_0}\left(
 |T|^2-2k T(\nabla v,\nabla v)+(U-2kP_0)q
 +(-k'+hk-3bc/(2A_0^2))q^2\right).
\]
Now $U-2kP_0=3b/(v^4 A_0)$ by substitution. The trace-free part of $dv\otimes dv$ has squared norm $q^2/2$, so after completing the square the remaining coefficient of $q^2$ is
\[
 \frac{3b}{4v^2 A_0}+\frac{3bc}{4A_0^2}
                  -\frac{9b^2}{32v^2 A_0^2}\ge0 .
\]
Indeed this coefficient is $b(15b+48cv^2)/(32v^2 A_0^2)$. For the linear coefficient put $N=(b-cC)v+c/v-b/v^3$. Then
\[
 U-2kP_0=v^{-4}+\frac{N'-N/v}{2A_0},
 \qquad N'-N/v=-2c/v^2+4b/v^4.
\]
This checks both cancellations without any division by the gradient. Consequently $v$ is constant if $b>0$.

When $b=0$ we still get $T=0$, so the rotation of $\nabla v$ by a right angle is a Killing field and $\nabla q=(\Delta v)\nabla v$. Equation (A.4) gives $q=D_0/v-1/v^2-C$ for a constant $D_0$, by differentiating $vq+1/v+Cv$. If $r<s$ are the extreme values of $v$, the right hand side factors as $C(v-r)(s-v)/v^2$. Its derivative in $v$ equals $\Delta v$ by (A.4), also at the extrema. At each of these fixed points the derivative of the Killing field is an infinitesimal rotation with speed $|\Delta v|/2$. These speeds must coincide, since a time map fixing a point with identity differential is the identity isometry, and hence each speed gives the same least positive period. Yet they equal $C(s-r)/(2r^2)$ and $C(s-r)/(2s^2)$. This contradiction proves constancy. In either case Gauss--Bonnet and unit area radius give $K_g=1$ and $C=1$. This finishes the stationarity lemma.

\section{Connectivity via the Onofri functional}\label{sec:paths}

If a smooth triple with $0<C<1$ has no direction of strict increase toward another smooth feasible triple, smooth approximation gives (A.2) with $b=0,c=1$, a contradiction. This proves the first assertion in Section~\ref{sec:convex}. Constants in $w$ may always be adjusted for normalization, since (A.1), $C$ and $I$ are unchanged.

Fix $0<x<1$. In a component of smooth triples with $C>x$, using finite piecewise smooth paths, take a sequence $T_j$ minimizing $I$ within this component. We normalize $\int e^{2w_j}=1$, $\int d_j=0$ and center the area measures by conformal diffeomorphisms, so $\int y e^{2w_j}=0$ for the position vector $y$ on the unit sphere. To recall the centering argument, the conformal maps
\[
 y\longmapsto p+(1-|p|^2)(y+p)/|y+p|^2,\qquad |p|<1 ,
\]
have barycenters against any smooth probability measure extending continuously to the identity on the boundary of the parameter ball by dominated convergence. One barycenter therefore vanishes. Pull back by the inverse map. A pullback by $\Phi$ with conformal factor $e^\omega$ sends the triple to $(w\circ\Phi+\omega,d\circ\Phi,e^\omega m\circ\Phi)$, preserving feasibility and charge and connected by the parameter path to the original triple. It also preserves $I$ by conformal invariance of Dirichlet energy, integration by parts with $1-\Delta\omega=e^{2\omega}$ and $I(\omega)=0$ by the equality case of Onofri \cite{CG,Moser,Onofri,Aubin}.

Onofri gives $I\ge0$, and the centered Aubin inequality \cite{CG,Moser,Onofri,Aubin} bounds $\int|\nabla w_j|^2$ since $\alpha\int|\nabla w_j|^2+2\int w_j$ is bounded below for some $\alpha<1$. Then the means are bounded as well. By (A.1) and Poincar\'e the triples are bounded in $H^1\times H^1\times L^2$. Pass to a weak limit $T\in\mathcal F$ with $C\ge x$.

\subsection{Separation at the limiting triple}

There is no $\widetilde T\in\mathcal F$ such that
\[
 C'(T)[\widetilde T-T]>0,\qquad I'(T)[\widetilde T-T]<0 .
\]
Otherwise approximate the target by a fixed smooth feasible triple retaining both signs. Along the segments from $T_j$ to this target the initial charge derivatives converge to the limiting derivative by strong convergence of the exponentials and of the factors $w_j$ in finite powers. The initial $I$ derivatives have limsup at most the limiting derivative by the negative squared gradient term. The uniform second derivative bounds give a common positive segment length of increasing charge and uniformly decreasing $I$, contradicting the component infimum. Separating the convex image of feasible directions under $(C',-I')$ from the open positive quadrant in $\mathbb R^2$ yields (A.2). Thus the limiting metric is round.

To spell out the semicontinuous step, at a normalized $w_j$ and a fixed target $\widetilde w$ the initial energy derivative is
\[
 \int\nabla w_j\cdot\nabla\widetilde w-\int|\nabla w_j|^2
 +\int(\widetilde w-w_j)-\int(\widetilde w-w_j)e^{2w_j}.
\]
The second term is upper semicontinuous and the others are continuous along the sequence. Thus both strict inequalities at the weak limit give uniform margins at the smooth approximants. Choosing a small segment length using these margins and the second derivative bound keeps $C>x$ for its whole length, including when the limiting $C$ is exactly $x$. Its endpoint then violates the infimum in the original path component.

\subsection{Returning from the weak limit}

Finally the smooth triple $T_*=(w,0,e^w)$ is feasible with charge one. Along segments from $T_j$ to $T_*$ the charges converge in $C^1([0,1])$ to $(1-s)C+s$. Indeed for fixed $s$ the exponential convergence and weak profile convergence give the values and first derivatives as above, and the second derivative bounds give uniformity. If $C=x$ the limiting slope is strictly positive, and if $C>x$ there is a uniform margin. Thus for large $j$ the segment stays in the component. It does not matter that $d,m$ in the limiting triple need not be smooth when the multiplier $c$ vanishes. The target triple only uses the limiting $w$. Its feasibility follows from $1-\Delta w=e^{2w}$. If one wishes to compare two such terminal triples, their metrics are related by a conformal map of the round sphere. The orientation-preserving M\"obius group is connected, and pulling back along a path in this group keeps $C=1$. Thus every component joins the same set of terminal triples. This proves both assertions of Section~\ref{sec:convex} without needing strong convergence of the minimizing sequence.

\section{An area-preserving charged path}\label{sec:gampath}

Suppose the spectral condition of Theorem B holds. The constant test and Cauchy--Schwarz give $|X|\le a$ with equality only at constant profile on a round sphere, since equality makes the constant test a null vector. Also $|B|\le|X|$.

We construct a smooth path $(\gamma_t,f_t)$, $0\le t\le1$, ending at a round metric of the same area with constant profile $B/a^2$. It is stationary near one, has fixed area form, and for some $\delta>0$ satisfies
\[
 \lambda_1(L_{\gamma_t}-|f_t|^2)\ge\delta t^2,\qquad
 \dot\gamma_t,\dot f_t=O(t).
 \tag{A.5}
\]
Its charge vector $X_t$ stays at $X$ and then travels along the segment to $B$ without backtracking.

First take $0<|X|<a$. Normalize to area radius one by dividing the metric by $a^2$ and multiplying the profile by $a$, and set $x=|X|/a$. Project the normalized profile onto the direction of $X$ by linearly damping its orthogonal component at fixed metric. This preserves flux. If the component is nonzero, the spectral bottom increases with at least a linear lower bound in the interpolation parameter, by concavity of the eigenvalue along linear profile paths and strict increase at the endpoint by testing its positive ground state. Omit this stage if the component is zero.

Use uniformization and the first eigenfunction to represent the scalar component along $X$ by a smooth triple with $C=x$. Take first a short segment with $C\ge x+\delta_1 s$ by Section~\ref{sec:convex}, then a path with $C>x$ to $T_*$ of Section~\ref{sec:paths}. Normalize the area along the path by shifting $w$. Replace each profile $m e^{-w}$ by $(x/C)m e^{-w}$ to keep the charge fixed. For an explicit estimate let $F=m e^{-w}$ denote the current unscaled profile, and write $\phi_s$ for the positive normalized ground state after scaling the profile. The form inequality from (A.1) gives
\[
 \lambda_1(L_g-(x/C)^2 F^2)\ \ge\
 (1-x^2/C^2)\int F^2\phi_s^2\,dA_g,
 \qquad \int\phi_s^2\,dA_g=1 .
\]
The spectral bottom is strictly positive after the initial point by the nontrivial potential gain $(1-x^2/C^2)m^2 e^{-2w}$. On the initial segment it is bounded below by a positive multiple of $s$, since the integral of $m^2e^{-2w}$ against the squared normalized ground state of the scaled operator stays bounded below by continuity. The terminal profile in original units is $X/a^2$. At the round end interpolate linearly to $B/a^2$. If $|X|=a$, start directly with this last stage, whose eigenvalue has a positive linear lower bound by concavity and $|B|<a$.

The initial linear bound for damping is a direct application of the variational formula. For two profiles $F_0,F_1$ on a fixed metric and $F_s=(1-s)F_0+sF_1$,
\[
 L-|F_s|^2=(1-s)(L-|F_0|^2)+s(L-|F_1|^2)
                    +s(1-s)|F_1-F_0|^2.
\]
The bottom eigenvalue is the infimum of the associated form on the unit sphere. It is therefore at least the convex combination of the endpoint eigenvalues. When $F_1$ is obtained by orthogonal projection, the lost potential is the squared norm of the discarded part. Testing on the positive ground state at the projected endpoint shows that the final eigenvalue is strictly larger unless that part vanished identically.

If $X=0$ then $B=0$. First damp any nonzero profile to zero, gaining a linear lower bound as before. At zero profile use the uniformization path $e^{2(1-s)w}\sigma$ to roundness, with constant rescalings to retain the area. Before rescaling, the quadratic form on a test $u$ is
\[
 \int\left(|\nabla u|^2+(1-(1-s)\Delta w)u^2\right)\ge s\int u^2
\]
by affinity and initial stability. Uniform equivalence gives the required linear eigenvalue bound.

\subsection{Fixing the area form}

Join pieces by smooth increasing reparametrizations flat at the internal joints, starting like $t^2$ at the very first point and ending stationary. Restore fixed area form by pulling back along the flow of gradient fields whose divergence equals minus the logarithmic derivative of the current area form, solvable smoothly since area is constant. This preserves flux and spectrum and the initial derivative bounds. More explicitly write $\omega_t=dA_{\gamma_t}$ before making this correction, and solve
\[
 \Delta_{\gamma_t} p_t=-\dot\omega_t/\omega_t,\qquad
 \int p_t\,\omega_t=0 .
\]
The velocity $\nabla_{\gamma_t}p_t$ is $O(t)$ near the initial time by elliptic estimates. For its flow $\Psi_t$ one has
\[
 \frac{d}{dt}\Psi_t^*\omega_t
 =\Psi_t^*(\dot\omega_t+\Delta_{\gamma_t}p_t\,\omega_t)=0 .
\]
The scalar components of the profiles are composed with $\Psi_t$ and the metric is pulled back. The fluxes are unchanged and the first derivatives of the new pair are still $O(t)$. Near the final time the velocity is identically zero. This proves (A.5).

\section{Realization of the mass range}\label{sec:collar}
The lower bounds, the endpoint rigidity, the budget inequality and strict subextremality for $B$ have been proved in Sections~\ref{sec:comparison}--\ref{sec:rigid}. The stability test follows from the second variation in the outward direction of the positive first eigenfunction of $L_\gamma-|f|^2$. Indeed at a minimal boundary the Gauss equation gives
\[
 \operatorname{Ric}(\nu,\nu)+|\mathrm{II}|^2
             =(R+|\mathrm{II}|^2)/2-K_\gamma\ge |f|^2-K_\gamma.
\]

\subsection{Transport along the collar}

For a smooth parameter family of the stability operators the ground eigenvalue is simple. To see the relevant smooth dependence, append the normalization equation to the eigenvalue equation. Its derivative in the eigenfunction and eigenvalue is an isomorphism from $C^{2,\alpha}\times\mathbb R$ to $C^{0,\alpha}\times\mathbb R$. Pairing with the eigenfunction determines the scalar variation in the equation. Invert the operator shifted by the eigenvalue on its orthogonal complement and use the normalization to determine the last component. The implicit function theorem and elliptic bootstrapping give smooth dependence, with consistent sign chosen by positivity. See also the appendix in \cite{MS}.

Use the positive normalized first eigenfunction $u$ along (A.5) with mean square one, smooth by simplicity and one near the terminal end. For large $L$ and small $0<\epsilon<1$, set
\[
 G=L^2u^2dt^2+S^2\gamma_t,\quad S=1+\epsilon t^4,\quad
 \nu=(Lu)^{-1}\partial_t,\quad
 E_i=S^{-2}f_{t,i}\nu+(LuS^2)^{-1}Z_{t,i}.
\]
Solve $\operatorname{div}_{\gamma_t} Z_{t,i}=\dot X_{t,i}/a^2-\dot f_{t,i}$ by the gradient solution in the initial metric. The area form is fixed, so divergence is unchanged and the source has mean zero. Thus $Z=O(t)$, vanishing near one. The ambient volume form gives $\rho=\dot X_t/(a^2LuS^2)$, so the variation on the collar is exactly $\tau(B-X)$.

Indeed in the volume density $Lu S^2\,dA_{\gamma_0}\,dt$ the coordinate flux components are $f_t$ and $Z_t$ after multiplication by $Lu S^2$. Thus
\[
 \int_{[0,1]\times S^2}\tau(\rho)\,dV
 =4\pi\int_0^1\tau(\dot X_t)\,dt=4\pi\tau(B-X).
\]
The formula also applies when $B=X$, in which case every field is divergence free throughout the collar. The trace of the tangential correction is zero at $t=0$.

\subsection{Curvature and endpoint estimates}

With leaf mean curvature $H=2S'/(LuS)$, the Gauss and variation equations give
\[
 \tfrac12 R_G=S^{-2}(K_{\gamma_t}-u^{-1}\Delta_{\gamma_t} u)
                -(H^2+|\mathrm{II}|^2)/2-(Lu)^{-1}\partial_t H .
\]
The last two terms are $O(t^2/L^2)$ uniformly by (A.5), $S''=O(t^2)$ and the second fundamental form $(2Lu)^{-1}\partial_t(S^2\gamma_t)$. The tangential energy is of the same order. Consequently
\[
 \tfrac12 R_G-|E|^2\ge S^{-2}\delta t^2+
      (S^{-2}-S^{-4})|f_t|^2-O(t^2/L^2).
\]
This suffices for $L$ large. At zero the boundary is totally geodesic, and the remaining leaves have positive mean curvature.

To derive the scalar identity take the trace of the normal variation with lapse $N=Lu$. The mean curvature evolves by
\[
 \partial_t H=-\Delta_{\rm leaf} N
       -N\big(\operatorname{Ric}(\nu,\nu)+|\mathrm{II}|^2\big).
\]
Eliminating the normal Ricci component using the Gauss equation yields the stated formula. Since the leaf area element is $S^2\,dA_{\gamma_0}$, the derivative of $\gamma_t$ makes no contribution to $H$. In particular the estimate on $\partial_t H$ needs no positive lower bound for the initial eigenvalue. This is where the fourth power in $S$ matters. A quadratic area change with nonzero second derivative would require a strict spectral margin at $t=0$.

\subsection{Joining to a spherical end}

At the round end use the radius $r=aS$ and arclength $s$ and continue as
\[
 G=\frac{dr^2}{1-2M(r)/r}+r^2\sigma,\qquad E_i=z_i(r)\nu/r^2 .
\]
Here the end round metric can be identified with $\sigma$ up to scale. The condition is $2M'\ge |z|^2/r^2$ since $R_G=4M'/r^2$, and the variation is $\int\tau(z')\,dr$. Initially $z=B$ and $2M=r(1-(dr/ds)^2)$, with $dr/ds=4a\epsilon t^3/L$. At $t=1$ the inequality is strict and $2M'=1-(dr/ds)^2-2r\,d^2 r/ds^2<1$. Continue for a short interval of radius length at most $\epsilon a$ and smoothly blend $2M'$ to $|B|^2/r^2$ while retaining both bounds, allowing equality in the lower bound. Then keep this derivative until radius $T$ large, so $r-2M$ is increasing.

On $[T,2T]$ move $z$ from $B$ to $Y$, then from $Y$ to $Y+d e$ and back, along straight segments with smooth monotone parameters flat at the endpoints. Here $e$ is any fixed unit vector and
\[
 d=\frac{D-\tau(B-X)-\tau(Y-B)}{\tau(e)+\tau(-e)}\ge0.
\]
Hold $z=Y$ thereafter. This spends exactly the prescribed variation. With $2M'=|z|^2/r^2$ from $T$ on, the limiting mass is
\[
 \frac a2+\frac{|B|^2}{2a}+O(\epsilon+1/T)
\]
by integrating the radial derivative and using the initial formula at $r=a(1+\epsilon)$. For target mass $m_0$ above the infimum choose $\epsilon$ sufficiently small and $T>4m_0$ sufficiently large that the limiting value is smaller than $m_0$. Add the difference times a nonnegative smooth unit integral bump in $(3T,4T)$ to $M'$. Then $2M<r$ throughout $r\ge T$ since $M\le m_0$. The final end is exactly Reissner--Nordstr\"om of ADM mass $m_0$, used only at large radius.

The choices may be made uniformly for arbitrarily large $L$. In the radial coordinate the initial value of $M$ differs from $a/2$ by $O(\epsilon)$ since the squared radial speed is $O(\epsilon^2/L^2)$. On the short interpolation interval the derivative of $M$ lies between zero and $1/2$. If $r_1$ is the right endpoint, integration from $r_1$ to $T$ adds exactly
\[
                  \frac{|B|^2}{2}\left(\frac1{r_1}-\frac1T\right).
\]
All charges used beyond $T$ are bounded in terms of the prescribed data. Their radial mass contribution before the last bump is therefore $O(1/T)$. This proves the uniform mass estimate. The final metric coefficient is $1-2m_0/r+|Y|^2/r^2$ in the denominator, with no requirement on its zeros below the tail where it is used.

Positive mean curvature of all exterior leaves excludes other closed minimal surfaces by the maximum principle. The closed pullback of the boundary area form under the product projection has comass one at the boundary and strictly less elsewhere, proving strict outer minimization by integration over any enclosure, also for finite-perimeter enclosures by Gauss--Green. Product topology gives the homology condition. The trial function $t$ on the collar extended by one has Dirichlet energy $O(1/L)$ uniformly in $\epsilon$, giving the capacity assertion.

\section{Optimal profiles on a fixed metric}\label{sec:examples}
The maximum principle used above can also be seen at a maximum of the foliation parameter on a putative interior closed minimal surface. The tangent planes agree at that point, so the surface Laplacian of the parameter is the norm of its gradient times the positive leaf mean curvature. This contradicts maximality. For the area comparison one integrates the closed two-form over homologous boundaries. On a competitor anywhere off the horizon the strict comass bound applies on the reduced boundary there. If the reduced boundary has no such part, the enclosure has constant characteristic function in the connected exterior and boundedness forces it to be the initial region. The same reasoning will apply to the other product constructions below.

Finally $D=0$ and $Y=X$ give the divergence-free case. For $\lambda_1(L_\gamma)>0$ small and large multiples of the positive ground state are ordered sub- and supersolutions for $L_\gamma v=v^{-3}$. Monotone iteration after adding a sufficiently large constant times $v$ to both sides on their common range gives a smooth solution by elliptic estimates. Strict positivity and the decreasing right hand side give uniqueness by testing the difference. Every feasible vector profile satisfies
\[
 \left|\int f\,dA_\gamma\right|^2
 \le\int |f|^2v^2\,dA_\gamma\int v^{-2}\,dA_\gamma
 \le\left(\int v^{-2}\,dA_\gamma\right)^2.
\]
Every allowed flux follows by taking a constant vector of length at most one times $v^{-2}$, since $v$ is then a positive supersolution. A zero ground eigenvalue forces $f=0$ by the ground state test, and a negative one precludes stability. This proves both theorems.

\subsection{The shape of the optimal flux}

Write $d\beta=dA_\gamma/(4\pi)$, so that $\int d\beta=a^2$. Assume $\lambda_1(L_\gamma)>0$ and define
\[
 \mathcal Q(\gamma)=\int v^{-2}\,d\beta,
 \qquad
 \mathcal E(u)=\int(|\nabla u|^2+K_\gamma u^2)\,d\beta.
\]
The charge radius $\mathcal Q$ depends only on the intrinsic metric. We give a variational description and estimates measuring what is lost by imposing a constant profile.

\begin{proposition}\label{prop:shape}
The following identities and bounds hold, with the infimum taken over positive smooth functions.
\begin{align*}
 \mathcal Q(\gamma)&=\inf_u\frac12\left(\mathcal E(u)+\int u^{-2}\,d\beta\right)\\
 &=\inf_u\sqrt{\mathcal E(u)\int u^{-2}\,d\beta},\\
 a^2\sqrt{\lambda_1(L_\gamma)}
 &\ \le\ \mathcal Q(\gamma)\ \le a .
\end{align*}
Either equality in the last line requires a round metric and conversely. For a constant unit vector $e$, stability gives
\[
 \int |f-e v^{-2}|^2v^2\,d\beta
 \ \le\ 2\big(\mathcal Q(\gamma)-e\cdot X\big).
\]
\end{proposition}

\begin{proof}
The first functional is strictly convex on the positive cone by positivity of $L_\gamma$ and strict convexity of the negative power. Its derivative at $v$ is zero. Testing $L_\gamma v=v^{-3}$ by $v$ gives $\mathcal E(v)=\mathcal Q$. This proves the first equality. Minimizing over constant rescalings of $u$ yields the second. A constant test gives the upper bound by Gauss--Bonnet. If equality holds then a constant, after rescaling, minimizes the first functional. The equation implies constant curvature.

For the other inequality use the spectral bound on $\mathcal E(v)$ and Cauchy--Schwarz for $v,v^{-1}$. Equality forces $v$ constant, hence roundness. Conversely, on a round sphere $v=\sqrt a$ and both equalities hold. Expanding the square in the last assertion uses $\int |f|^2v^2\,d\beta\le\mathcal Q$, precisely the stability test evaluated at $v$.
\end{proof}

Thus on a nonround metric with positive spectrum, the largest attainable flux has magnitude strictly greater than the largest magnitude allowed for a constant normal field. The latter is $a^2\sqrt{\lambda_1(L_\gamma)}$. At maximal magnitude there is no freedom in the normal field. For a nonzero flux take $e=X/|X|$. The weighted square estimate gives convergence of profiles even for a sequence of different flux directions, after rotating the directions to a fixed unit vector. No compactness of the ambient exteriors is needed.

\begin{corollary}\label{cor:deficit}
If $\lambda_1(L_\gamma)>0$, then
\[
 a-\mathcal Q(\gamma)\ge
 \tfrac12\mathcal E(v-\sqrt a).
\]
Moreover, as a function of the conformal metric $e^{2th}\gamma$ the charge radius is differentiable at $t=0$, with derivative
\[
 \int h\left(v^{-2}-\tfrac12\Delta_\gamma(v^2)\right)\,d\beta .
\]
\end{corollary}
\begin{proof}
At the constant test $\sqrt a$ the first functional in Proposition~\ref{prop:shape} has value $a$. Expand its quadratic term at $v$ and use the tangent inequality for the convex term. The linear terms cancel. For the derivative, the linearization in $v$ is $L_\gamma+3v^{-4}$, an invertible elliptic operator by strict positivity. Hence the positive solution is smooth along smooth variations by the implicit function theorem. In the first variational formula for $\mathcal Q$ the derivative from $v$ vanishes. The Dirichlet energy is conformally invariant, the curvature measure varies by $-\Delta_\gamma h\,d\beta$, and the area measure by $2h\,d\beta$. Integration by parts gives the claim.
\end{proof}

Under the area constraint the stationary equation for $\mathcal Q$ says that $v^{-2}-\Delta_\gamma(v^2)/2$ is constant. At area $4\pi$ this is exactly the case $b=0$ of the two-equation system (A.4) and the constant is $\mathcal Q$. The rotation-period argument in Section~\ref{sec:station} excludes every nonround solution.

\subsection{A prescription allowing sources}

If only $X$ is given on a fixed sphere with positive first curvature eigenvalue, the spectral condition in Theorem B is equivalent, after choice of profile, to $|X|\le\mathcal Q(\gamma)$. The conditions on $Y,D$ and $q$ are unchanged. In particular a round sphere with $|X|=a$ is admissible as soon as $D\ge\tau(Y-X)$ and $q<a$. The strict restriction in Theorem A would exclude this example. For a metric at the zero eigenvalue the same statement holds with $\mathcal Q=0$ by the ground state test.

Consider a single field and let the prices on positive and negative sources be $u_+>0$ and $u_->0$ per unit absolute charge. Write
\[
 s=\frac{D-\tau(Y-X)}{u_++u_-}.
\]
For a nonnegative $s$ the full interval of intermediate fluxes is
\[
 [\min(X,Y)-s,\ \max(X,Y)+s].
\]
Indeed the two-leg price is constant on the segment between $X$ and $Y$, and increases at rate $u_++u_-$ outside that segment. Taking the distance of this interval from zero gives the exact effective charge. Thus the variation beyond the direct transport cost affects the mass only until the interval contains zero. These conclusions use both signs of source and have no implication for extensions required to satisfy a pointwise inequality involving $|\operatorname{div}E|$.

\section{Prescribing mass and capacity together}\label{sec:rectangle}
Here the intrinsic metric and the normal field may vary while the horizon area and flux remain fixed. Fix $a>0$, $X,Y\in\mathbb R^\ell$, a source cost $\tau$ as in Theorem B, a number $D\ge0$, and one exponent $1<p<3$. Use the quantities in Sections~\ref{sec:comparison} and \ref{sec:capacity}.
\textbf{Theorem C.} Feasibility of $(a,X,Y,D)$ is equivalent to
\[
              D\ge\tau(Y-X),\qquad |X|\le a,\qquad q<a.                \tag{Q.6}
\]
For each such choice the exact range of $(m,C_p)$ is
\[
                         (m_*,\infty)\times(0,C_*)                     \tag{Q.7}
\]
together with the single point $(m_*,C_*)$ if $X=Y$ and $D=0$. Every point is realized by smooth spherical data with compactly supported sources. The additional point occurs only on the Reissner--Nordstr\"om exterior
\[
       g=F_*^{-1}dr^2+r^2g_{\mathbb S^2},\qquad E_i=B_i\nu/r^2,
\]
where $\nu$ is the outward unit radial vector and the horizon is included in distance coordinates. This includes Schwarzschild.

At $p=2$ the stated capacity endpoint follows by substituting $u=\sqrt{1-a/r}$ in $I_*$. For one field, taking $D=|Y-X|$ forces the source to have one sign. Under $X\operatorname{div}E\ge0$ with $X\ne0$ the radius of charge in the formulas is $|X|$. Under $Y\operatorname{div}E\le0$ with $Y\ne0$ it is $|Y|$. These recover the two mass comparisons of \cite{McC} and add exact simultaneous prescription. Without either sign condition, $q$ can decrease all the way to zero. In particular if only the endpoint charges and area are fixed, allowing arbitrary source variation gives the open rectangle for $q=0$ whenever $|X|\le a$, with its equality point only for $X=Y=0$.

\subsection{The two radial parameters}
The necessary inequalities and rigidity have already been proved. In the extremal metric of the comparison, the area coordinate and radial flux give the stated capacity by direct integration. We construct the remaining pairs.
Fix the data in (Q.6), a target mass $m>m_*$ and a target resistance $I>I_*$. Use a small $\delta>0$ and large $L$. Write
\[
       g=F^{-1}dr^2+r^2 g_{\mathbb S^2},\quad
       F=1-\frac{2M(r)}r,\quad E_i=\frac{z_i(r)}{r^2}\nu.
\]
For $F>0$ the scalar curvature is $4M'/r^2$, the divergence tuple is $\sqrt F z'/r^2$, and the normalized total variation of the source is exactly $\int_a^\infty \tau(z')dr$. The last formula follows from positive homogeneity, independently of $F$. In distance $s$, $dr/ds=\sqrt F$ and $d^2r/ds^2=F'/2$, giving the curvature formula by the warped product identity. The capacity resistance is exactly
\[
                      \int_a^\infty r^{-b} F^{-1/2}\,dr.              \tag{Q.8}
\]
Indeed rotational averaging does not increase energy, and the radial one-variable minimization is equality in H\"older with derivative proportional to this integrand.

\subsection{The path of fluxes}

On $a<r\le a+\delta$ set
\[
                 z=X+(B-X)\chi((r-a)/\delta).
\]
Here $\chi$ is nondecreasing from zero to one and identically one near one. For $|X|<a$ take a smooth step flat near zero. For $|X|=a$ take $\chi(t)=t^{1/3}$ near zero, smooth for $t>0$, with $\chi(t)\ge c t^{1/3}$ on $[0,1]$ for some $c>0$. One can compose $t^{1/3}$ with an increasing smooth saturation equal to the identity near zero and equal to one near one.

Stay at $B$ until radius $L$. On $[L,2L]$ follow the straight segment from $B$ to $Y$ and then an excursion from $Y$ to $Y+d e$ and back, using smooth monotone steps flat at the joins. Here $e$ is any fixed unit vector and
\[
             d=\frac{D-\tau(B-X)-\tau(Y-B)}{\tau(e)+\tau(-e)}\ge0 .
\]
Stay at $Y$ thereafter. This gives exactly the required variation and the fluxes are uniformly bounded. Throughout $a<r<L$ we have $|z|<r$.

\subsection{Two independent geometric adjustments}

Let $\eta_\delta$ be a smooth cutoff between zero and one equal to one for $a\le r\le a+\delta$ and zero beyond $a+2\delta$. For $0\le\theta<1$ prescribe $M(a)=a/2$ and
\[
       2M'(r)=\frac{|z|^2}{r^2}
            +\theta\eta_\delta(r)\left(1-\frac{|z|^2}{r^2}\right)
            +2k_\theta\psi_L(r),                                     \tag{Q.9}
\]
with $\psi_L$ a nonnegative smooth bump of integral one in $(3L,4L)$. Without the last term the mass at infinity is $m_*+O(\delta+1/L)$ uniformly in $\theta$. This follows by comparison with the integral of $q^2/(2r^2)$, changed only on $[a,a+2\delta]$ and from $L$ onward. Therefore for small $\delta$ and large $L$ there is a bounded positive $k_\theta$ depending continuously on $\theta$ that fixes the ADM mass at $m$. To see continuity of the mass adjustment, for fixed $\delta,L$ the derivative without the last term is affine in $\theta$, with parameter dependence confined to an interval of length $2\delta$. Integrating gives an affine function of $\theta$ on the closed parameter interval, even though only parameters below one will give valid metrics. Subtracting this function from the target mass defines $k_\theta$. The ADM normalization can also be checked directly. In the asymptotic coordinates write $g_{ij}=\delta_{ij}+A(r)n_i n_j$ with $n=x/r$ and $A=F^{-1}-1$. Then
\[
 \partial_jg_{ij}-\partial_i g_{jj}=2A n_i/r
\]
and the mass integral at radius $r$ is $rA/2=M/F$. The radial ADM formula gives $M(\infty)$, also immediate from the exact tail $F=1-2m/r+|Y|^2/r^2$. Take $L>4m$. Before $L$,
\[
               rF=\int_a^r(1-\theta\eta_\delta(s))
                           \left(1-\frac{|z(s)|^2}{s^2}\right)\,ds>0,
\]
and from $L$ onward $F\ge1-2m/r>0$. Equation (Q.9) gives $R\ge2|E|^2$.

For $|X|<a$ the simple zero of $F$ gives smooth data in the coordinate $\sqrt{r-a}$. At $|X|=a$, write $y=(r-a)^{1/3}$. The expansion of $1-|z|^2/r^2$ starts with a strictly positive multiple of $y$, since $X\cdot(X-B)>0$. Thus $F$ is $y^4$ times a smooth strictly positive factor in $y$ near zero, and $dr^2/F$ is a smooth positive multiple of $dy^2$. The flux is smooth there too. In both cases the horizon is minimal and the scalar inequality extends by continuity. This accounts for the potentially degenerate endpoint $|X|=a$ with $q<a$.

Every sphere above $a$ has positive outward mean curvature. A closed minimal surface in the interior is impossible by taking the maximum of the radius there, where its tangential Laplacian would be $2F/r>0$. The pullback of the horizon area form under radial projection has comass $(a/r)^2$, strictly below one for $r>a$. Flux comparison gives strict outer minimization, also for finite-perimeter enclosures by Gauss--Green.

\subsection{Controlling the resistance at exactly the prescribed mass}

At $\theta=0$ the resistance in (Q.8) tends to $I_*$ as $\delta\to0$ and $L\to\infty$. To check uniform integrability, write $x=r-a$. On $0<x<\delta$ one has
\[
                     F\ge c_1\delta^{-1/3}x^{4/3}
\]
for a fixed $c_1>0$. In the degenerate case use $|z|\le a-(a-q)\chi$ in the integral for $rF$. In the other case a fixed positive lower bound for $1-|z|^2/r^2$ gives the stronger bound by a multiple of $x$. This first interval contributes $O(\sqrt\delta)$. On $\delta\le x\le a$ the integral through $\delta$ is bounded below by a positive constant times $\delta$ and the integrand beyond it is bounded below by $1-q^2/a^2$ for $r<L$, giving $F\ge c_2 x$. Away from $a$ the metrics converge locally to the model, and the common mass bound controls the integrable tail. This proves the limit.

Now fix $\delta,L$ so that the resistance at zero lies below the target. On $(a,a+\delta)$ the entire $F$ is multiplied by $1-\theta$ relative to $\theta=0$, so resistance tends to infinity as $\theta\uparrow1$. It is continuous on every compact parameter interval in $[0,1)$ by the same bounds with the factor $1-\theta$ through radius $L$, and the uniform exterior estimates thereafter. The intermediate value theorem achieves (Q.8) exactly. Neither the variation, the endpoint charges, the area nor the ADM mass changes during this adjustment. This proves (Q.7).

\section{Positive mean curvature and full traces}\label{sec:trace}
In this section the boundary has strictly positive mean curvature. We restore the divergence-free condition and use $B$ for a tensor.
Let a smooth two-sphere $(S^2,\gamma)$ of area $4\pi a^2$ carry a smooth symmetric tensor $B$ with $H=\operatorname{tr}_\gamma B>0$ pointwise. Prescribe smooth normal components $f_i$ and tangent fields $T_i$ for finitely many electric fields, with total charges $X_i=(4\pi)^{-1}\int f_i\,dA_\gamma$. All normals point toward infinity, and the sign of $B$ gives positive mean curvature for Euclidean spheres with outward normal.

Use smooth complete asymptotically flat extensions with one end and topology $S^2\times[0,\infty)$, strictly outer minimizing boundary, no closed minimal surfaces, integrable scalar curvature and
\[
            R_G\ge2\sum_i|E_i|_G^2,\qquad \operatorname{div}_G E_i=0.
\]
Use the standard ADM normalization, $G-\delta=O_2(r^{-1})$ and $E_i=O_1(r^{-2})$, with one extra power of decay per derivative. Require $\mathrm{II}=B$ and $E_i=f_i\nu+T_i$ on the boundary.

\textbf{Theorem D.} If $\lambda_1(-\Delta_\gamma+K_\gamma-|f|^2)\ge0$, every ADM mass strictly above $(a^2+|X|^2)/(2a)$ occurs. The exterior can be taken exactly Reissner--Nordstr\"om near infinity and of arbitrarily small harmonic capacity at the boundary. There is no smallness assumption on $H$, $B^\circ$ or the $T_i$.

\textbf{Theorem E.} Suppose $\gamma$ is round, $H$ is a positive constant and $f=X/a^2$ is constant. Then the exact infimum, without any spectral hypothesis, is
\[
             m_*=\frac a2\big(1-a^2H^2/4\big)+\frac{|X|^2}{2a}       \tag{T.1}
\]
provided $1-2m_*/r+|X|^2/r^2>0$ for all $r\ge a$. This positivity holds automatically if $|X|\le a$. Every larger mass occurs. The infimum is attained if and only if $B^\circ=0$ and $T_i=0$ for all $i$.

The first bound is an upper estimate for the corresponding infimum. The second identifies it for the specified round data. Neither assertion prescribes vanishing scalar curvature surplus. For context see Chau and Han \cite{CH} for an uncharged mean-curvature bound, Alaee, Cabrera Pacheco and Cederbaum \cite{ACC} for charged minimal data, and McCormick \cite{McC} for charged Penrose bounds.

\subsection{The short collar}\label{sec:short}

Use coordinates $0\le t\le1$ and
\[
 G=U^2 dt^2+\eta\,\widetilde\gamma_t,\qquad \nu=U^{-1}\partial_t ,
\]
where $U$ is a fixed smooth positive function, $dA_{\widetilde\gamma_t}=dA_\gamma$, $\widetilde\gamma_0=\gamma$, $\eta(0)=1$. Let $\gamma_t$ be a fixed area-form preserving path with $\gamma_0=\gamma$ and $\dot\gamma_0=0$. Outside a short initial interval we take $\widetilde\gamma_t=\gamma_t$. Temporarily fix a smooth baseline $\eta_0(t)$ starting at one with $\eta_0'(0)<\min U(0,\cdot)H$ and $\eta_0'\ge0$. Put $P=U(0,\cdot)H-\eta_0'(0)>0$. For a small parameter $\delta>0$ set
\[
 \eta=\eta_0+\delta b(Pt/\delta),\qquad b(s)=\int_0^s\phi(r)\,dr
\]
where $\phi$ is positive for $0\le s<1$, zero thereafter, smooth with $\phi(0)=1$ and $-\phi'\ge\phi$ on $[0,1]$. For instance take $\phi(s)=\exp(-s/(1-s))$ before one. Write $b_\infty=b(1)$.

Choose $\beta>0$ with $\beta\max P<1/2$. On $0\le t\le\beta\delta$ let
\[
 \widetilde\gamma_t=\gamma_t\big(\exp(t\chi(t/\delta)A_t)\,\cdot,\cdot\big),
\]
where $\chi=1$ near zero and has support in $[0,\beta)$, and $A_t$ is the trace-free part of the endomorphism obtained by raising an index of $2U(0,\cdot) B^\circ$ in $\gamma_t$. This gives the required fixed area form and
\[
              \mathrm{II}_0=(2U(0,\cdot))^{-1}
                  (\eta'_0{}^{\,\mathrm{full}}\,\gamma
                  +2U(0,\cdot)B^\circ)=B ,
\]
where the full derivative means $\partial_t\eta(0)=U(0,\cdot)H$.

Let $f_t,Z_t$ be smooth families of normal flux densities and tangent fields, one for each component, starting at $f,0$, satisfying $\partial_t f_t+\operatorname{div}_{\gamma} Z_t=0$. Choose a smooth $\psi$ supported in $[0,\beta)$ with $\psi(0)=1$ and zero integral. Write $D=U(0,\cdot) T$ componentwise, and set
\[
 \widehat Z_t=Z_t+\psi(t/\delta)D,\qquad
 \widehat f_t=f_t-\delta\operatorname{div}_\gamma D
                             \int_0^{t/\delta}\psi(s)\,ds ,
 \qquad
 E=\frac{\widehat f_t}{\eta}\nu+\frac{\widehat Z_t}{U\eta}.
\]
The flux equation remains true, which gives divergence zero by the volume form $U\eta\,dA_\gamma\,dt$. The electric trace is the prescribed one, and these modifications disappear after $\beta\delta$.

In particular one can take $\psi$ by subtracting a smooth bump supported strictly between $0$ and $\beta$ from a cutoff equal to one near zero. Choose the coefficient of the bump so the two integrals agree. The cancellation removes the change in the normal flux density after the prescribed tangent field has been introduced. Without the cancellation that change could persist along the rest of the collar.

\subsection{Curvature comparison on the short interval}

The mean curvature is $\mathcal H=\eta_t/(U\eta)$. With $g_t=\eta\widetilde\gamma_t$, the Gauss and variation identities give
\[
 \frac12 R_G= K_{g_t}-U^{-1}\Delta_{g_t}U
       -\frac{\mathcal H^2+|\mathrm{II}|^2}{2}-U^{-1}\partial_t\mathcal H .
                                                                    \tag{T.2}
\]
Suppose the baseline collar with unmodified $\gamma_t,f_t,Z_t$ and $\bar\eta=\eta_0+\delta b_\infty$ satisfies $R/2\ge |E|^2$. The modified collar satisfies it as well for all sufficiently small $\delta$. Indeed on $0\le t\le\beta\delta$ all terms including electric energy are bounded independently of $\delta$ except $-\eta_{tt}/(U^2\eta)$, which is bounded below by $c_0/\delta-C$ for fixed $c_0>0$. Only first time derivatives of the trace-free modification occur in (T.2). On the remaining transition with $s=Pt/\delta<1$ the positive gain from the second derivative is at least $c_0|\phi'(s)|/\delta$. All other terms in (T.2) and the electric energy differ from the baseline by $O(|\phi'(s)|)$, since $b_\infty-b(s)\le\phi(s)$, $\eta_t-\bar\eta_t=P\phi(s)$ and the first two angular derivatives of the difference of factors are $O(\delta|\phi'(s)|)$ by $t/\delta\le1/\min P$. For detail on the uniformity at the flat end of the cutoff, write the last term of (T.2) in the form
\[
 -\frac{\eta_{tt}}{U^2\eta}
 +\frac{\eta_t U_t}{U^3\eta}
 +\frac{\eta_t^2}{U^2\eta^2}.
\]
In the first term take out the positive summand
\[
 \frac{P^2|\phi'(s)|}{\delta U^2\eta}.
\]
In the rest the only time derivatives of the angular metric are of first order. Where $t\ge\beta\delta$ the angular metric before multiplication by $\eta$ equals its baseline value. For an angular covariant derivative with respect to the fixed starting metric one has
\begin{align*}
 \nabla(\eta-\bar\eta)&=t\phi(s)\nabla P,\\
 \nabla^2(\eta-\bar\eta)&=
 t\phi(s)\nabla^2P+\frac{t^2}{\delta}\phi'(s)\,dP\otimes dP .
\end{align*}
Since $s\le1$ implies $t\le\delta/\min P$, these are $O(\delta|\phi'(s)|)$. The terms involving derivatives of $U$ obey the same comparison with a constant depending on $U$, which is fixed before $\delta$ is chosen. The squared second fundamental form involves only $\eta$, $\eta_t$ and the baseline tensor and its first time derivative. Its change is therefore $O(|\phi'(s)|)$. The estimate is relative to the positive summand even as every derivative of $\phi$ tends to zero. This proves the comparison. After $s\ge1$ the formulas agree with the baseline.

\subsection{General data}

The constant test and Cauchy--Schwarz give $|X|\le a$. First let $|X|<a$. Use the smooth path $(\gamma_t,f_t)$ of Section~\ref{sec:gampath} in its divergence-free case. It preserves area form and flux, starts at the prescribed data with zero first derivatives, ends stationary at round data with constant profile $X/a^2$, and satisfies
\[
             \lambda_1(-\Delta_{\gamma_t}+K_{\gamma_t}-|f_t|^2)
                       \ge c_1 t^2
\]
for some $c_1>0$. Solve $\operatorname{div}_\gamma Z_t=-\dot f_t$ by taking the gradient of the mean-zero Poisson solution, so $Z_t=O(t)$ and vanishes near one. Use $U=L u_t$ for the positive ground state normalized to mean square one, and $\eta_0=1+\epsilon t^4$, $0<\epsilon<1$, with $L$ sufficiently large. The baseline of Section~\ref{sec:short} satisfies
\[
 \tfrac12 R-|E|^2\ge
       c_1t^2/\bar\eta+(\bar\eta^{-1}-\bar\eta^{-2})|f_t|^2
                  -O(t^2/L^2)
\]
by (T.2), since $\dot\gamma_t,Z_t=O(t)$ and $\bar\eta_{tt}=O(t^2)$. The constants are uniform for $0<\delta,\epsilon<1$. Thus the short collar applies for sufficiently small $\delta$ after $L$ is fixed.

If $|X|=a$, equality in the constant test forces $f$ constant and $\gamma$ round, by using the constant function as a ground state. Take the constant path and $U=L$ with $Z_t=0$. Use $\eta_0=1+\delta t^4$. The term $(\bar\eta^{-1}-\bar\eta^{-2})|f|^2$ is bounded below by a positive constant times $\delta$ and the error in (T.2) is $O(\delta/L^2)$. This again gives a strict baseline bound for large $L$. The estimates of Section~\ref{sec:short} are uniform here, since baseline derivatives are bounded and $P$ is fixed.

Near $t=1$ the collar is spherical of radius $r=a\sqrt{\bar\eta}$ with positive radial speed $v=dr/ds$ for arclength $s=Lt$, and $E_i=X_i\nu/r^2$. Continue in the radius coordinate with metric
\[
               \frac{dr^2}{1-2M(r)/r}+r^2\sigma ,
               \qquad 2M=r(1-v^2)
\]
where $\sigma$ is round of radius one. The scalar condition is $2M'\ge|X|^2/r^2$. At the interface it is strict, with $2M'=1-v^2-2r\,d^2r/ds^2<1$ by strict convexity of $\sqrt{1+\delta b_\infty+\epsilon t^4}$ near one (taking $\epsilon=\delta$ in the extreme case). Continue the collar formula briefly and smoothly cut $2M'$ down to $|X|^2/r^2$ on an arbitrarily short interval, conserving both inequalities. Then $r-2M$ stays positive. Taking $\epsilon,\delta$ and the gluing interval to zero gives limiting ADM mass $a/2+|X|^2/(2a)$ by integration. Any prescribed larger value results by increasing $M'$ by a nonnegative smooth bump of the required integral at a radius exceeding twice the prescribed mass. The mean curvatures are positive throughout, precluding any closed minimal surface by the maximum principle. Strict outer minimization follows since the pullback of the initial area form by product projection has comass one at the boundary and strictly less elsewhere, by $\eta>1$ and then radial expansion. The trial potential $t$ on the collar extended by one has Dirichlet integral $O(1/L)$ since $u_t$ has a uniform positive lower bound. This proves Theorem D.

\subsection{The sharp round case}

Write $q=|X|$. In the exterior class specified above, the charged Hawking mass at the boundary gives a lower bound for ADM mass. For clarity, use Huisken and Ilmanen \cite[Smooth Start Lemma 2.4 and Sections 5 and 7]{HI} and the flux comparison in McCormick \cite[Section 3]{McC}. Apply the flow after smoothly capping the sphere inside, with the cap as initial region. Only the exterior enters the estimates. The weak flow from the strictly outer minimizing boundary has connected leaves by product topology. For almost all leaves of area $4\pi r^2$ the integrated scalar curvature is at least $8\pi q^2/r^2$ by divergence freedom and Cauchy--Schwarz. The weak Geroch inequality gives Hawking mass gain at least $\int_a^\infty (q^2/(2r^2))\,dr$, with limiting Hawking mass at most ADM mass. The starting Hawking mass is $a(1-a^2H^2/4)/2$. This proves (T.1). The short-time smooth flow from a smooth strictly mean-convex strictly outer minimizing sphere agrees with the weak flow. On this interval the Geroch inequality also retains the nonnegative integral of the squared trace-free second fundamental form, and the electric estimate retains the squared tangential field. If either boundary tensor is nonzero then continuity gives a strict gain. When both vanish the spherical metric of speed squared $1-2m_*/r+q^2/r^2$ and radial fields $X_i\nu/r^2$ gives equality, using the stated positivity. If $q\le a$, positivity follows since $r/2+q^2/(2r)$ is nondecreasing from a value strictly larger than $m_*$.

For the upper bound in Theorem E choose $0<h<H$ and take the constant round path with constant $f_t=f$, $Z_t=0$, $U=1$. Start with $\eta_0(t)=1+ht-Ct^2$ for $C$ a large positive constant and use just a short initial interval. By (T.2) the baseline has $R/2>|E|^2$ near zero for large $C$, uniformly in small $\delta$. The modified collar gives exactly the desired boundary data. End it at $t=2\delta/(H-h)$, after the transition, where $r\to a$ and $dr/dt\to ah/2$ as $\delta\downarrow0$. Thus the charged mass function
\[
                  m(r)=M(r)+q^2/(2r)
\]
there tends to $a(1-a^2 h^2/4)/2+q^2/(2a)$. Choose $h$ close enough to $H$ that this value is smaller than both the prescribed target mass and $\min_{r\ge a}(r/2+q^2/(2r))$, possible by hypothesis. Preserve both margins by taking $\delta$ small and smoothly cutting $m'\ge0$ to zero in an arbitrarily short radial interval. This produces positive speed throughout by the second margin. As above add a distant bump to $m'$ to attain the prescribed mass. The same area and mean curvature arguments verify all exterior requirements. This proves Theorem E.

\section{Monotone deformation of the curvature spectrum}\label{sec:spectrum}
We now return to intrinsic metrics. In the rest of the deformation argument $a$ denotes a diffusion coefficient, called $\alpha$ in the introduction. No horizon radius is used. We follow the sign convention of Theorem A.
Write $\Delta=\mathrm{div}\nabla$, and, for each fixed $a>0$, set
\[
 x(g)=\frac{|S^2|_g}{4\pi}\lambda_1(-a\Delta_g+K_g)
\]
on the smooth metrics of the two-sphere. Here $\lambda_1$ is the lowest eigenvalue and $K$ is Gaussian curvature.

\textbf{Theorem F.} There is a single strong deformation retraction $H$ of the entire space of smooth metrics onto the round metrics, continuous in the smooth topology, with
\[
  dA_{H(g,s)}=dA_g,\qquad x(H(g,s))=(1-s)x(g)+s,\qquad 0\le s\le1.
\]
In particular, for this fixed $a$ the same deformation works for every nonempty strict or weak superlevel, including negative thresholds. Each such space is contractible, also with a prescribed total area or a prescribed area form.

For every individual nonround metric there is also a smooth path to a round metric with fixed area form, stationary near the end, with $x$ nondecreasing and
\[
                      x(g_s)\ge x(g_0)+c s
\]
for some $c>0$. This smooth version allows a change of clock.

The zero threshold for $a=1$ goes back to \cite{MS}. See also Li and Mantoulidis \cite{LM} for the spaces defined using a Laplacian plus a multiple of scalar curvature. On a surface their coefficient in $-\Delta+kR$ is $k=1/(2a)$ after rescaling. Here the deformation is simultaneous over all thresholds, for each fixed $a$. In particular a path of area $4\pi r^2$ from a metric with $\lambda_1(-\Delta+K)>Q^2/r^4$ has a lower eigenvalue bound at least as good as its initial bound. It satisfies the path condition of \cite[Theorem 5.1]{ACC}. For $a=1$ and negative thresholds compare the path problem in \cite[Section 4]{CCM}.

\subsection{Initial gauges}
We explain the gauges used at the start of every step. Identify a smooth metric conformally with the round sphere by uniformization normalized by three distinct marked points. These maps vary continuously in the smooth topology. One local proof uses the equation that the trace-free part relative to $g$ of the pullback of $\sigma$ vanishes. At a conformal solution its map derivative, after identification and scaling, is the conformal Killing operator. This elliptic first order operator on surfaces is onto on the sphere, since a trace-free divergence-free symmetric tensor is the real part of a holomorphic quadratic differential and these vanish. The kernel consists of the infinitesimal M\"obius transformations, and evaluation at three distinct points is an isomorphism on that kernel by the three-point property. Hence the implicit function theorem in $C^{k+1,\alpha}$ for maps and $C^{k,\alpha}$ for metrics gives local continuous dependence for every $k\ge2$, with uniqueness matching the choices.

Center the resulting area probability measure by a M\"obius map. For completeness, the maps
\[
          y\mapsto p+(1-|p|^2)(y+p)/|y+p|^2,\qquad |p|<1,
\]
give barycenters extending as the identity on the parameter boundary by dominated convergence, so one vanishes. Two centering maps differ by a rotation. Indeed every orientation-preserving M\"obius map is a rotation followed by an axial dilation and another rotation, by the singular value decomposition in $\mathrm{SL}_2(\mathbb C)$. A nontrivial dilation strictly increases the axial coordinate away from the poles after a possible axis reversal, so cannot take a centered positive density to another centered one. Within the displayed family this gives a unique $p$ (the maps are the positive Hermitian factors, or use that the images of the origin of the ball under their inverses are $-p$). The parameter varies continuously by compactness of the closed ball and the same boundary limit. This is the usual Hersch centering \cite{Hersch}.

\subsection{Normalization and variations}

Rescale the area to $4\pi$. By uniformization write the metric as $e^{2w}\sigma$ on the unit round sphere. Use normalized round integration $\int 1=1$ and round derivatives unless marked. Put
\[
 p=e^{2w},\quad \int p=1,\quad \langle h\rangle_p=\int p h,
\]
\[
 J(w)=\tfrac12\log\int e^{2w},\qquad
 I(w)=\tfrac12\int|\nabla w|^2+\int w-J(w).
\]
Use $d$ for the log of the positive first eigenfunction with $\int d=0$, and $E=e^{2d}$. Then
\[
 1-\Delta(w+a d)=a|\nabla d|^2+xp,\qquad
 a\int|\nabla d|^2=1-x.                                             \tag{F.1}
\]
Thus $x\le1$ with equality precisely for round metrics. Under $\dot w=h$, $\langle h\rangle_p=0$, the Rayleigh quotient gives
\[
                  \dot x\int p E=\int E(-\Delta h-2xp h).            \tag{F.2}
\]
Indeed the Dirichlet term of the numerator is conformally invariant, its curvature term has density $1-\Delta w$, and the denominator uses $p$. The eigenpair varies smoothly by simplicity, elliptic regularity and the implicit function theorem.

Recall the analytic facts in Sections~\ref{sec:convex} and \ref{sec:paths}. Onofri gives $I\ge0$ with equality precisely at round metrics. Both $x$ and $I$ are unchanged under conformal changes of chart. A chart is centered if $\int y p=0$ for the sphere position vector $y$. In centered charts $I\le B$ bounds $\|w\|_{H^1}$ by Aubin's improved inequality. On bounded $H^1$ sets all fixed exponentials are bounded in every finite $L^q$ and are continuous there for weak $H^1$ convergence by Moser--Trudinger and compact embedding. See also Chang and Gui \cite{CG}. A normalized centered round factor is zero. We choose initial conformal charts continuously by three-point normalization and centering as in the preceding subsection.

\section{The fixed spectral constraint}\label{sec:specstation}

Use the unit round metric $\sigma$, normalized integration $\int 1=1$, and unmarked operators for $\sigma$. For now fix area $4\pi$ and $0<x<1$. Consider all pairs $(w,d)\in H^1\times H^1$ on the sphere satisfying distributionally
\[
 \nu=1-\Delta(w+a d)-a|\nabla d|^2-x e^{2w}\ge0 .                       \tag{S.1}
\]
For smooth pairs this means $e^d$ is a positive supersolution at eigenvalue $x$ for $g=e^{2w}\sigma$. Thus the lowest eigenvalue is at least $x$ by testing against its positive eigenfunction. Conversely if the bound holds we can take $d$ to be the logarithm of that eigenfunction. The area normalization $\int e^{2w}=1$ will be imposed only at the \textbf{start} of each deformation step. If a feasible pair has $\int e^{2w}>1$, restoring the area by a constant rescaling gives $\Lambda_a>x$.

The feasible set is convex and weakly closed, by testing with nonnegative smooth functions and using lower semicontinuity. Smooth feasible pairs are strongly dense, by rotational smoothing and Jensen's inequality. Write
\[
 J(w)=\tfrac12\log\int e^{2w},\qquad
 I(w)=\tfrac12\int|\nabla w|^2+\int w-J(w).
\]
On bounded $H^1$ sets each fixed exponential of $w,d$ is bounded in all finite $L^p$ and varies strongly in those spaces under weak convergence. This follows from Moser--Trudinger and Rellich compactness. In particular the first two derivatives of $J,I$ along bounded line segments are uniformly bounded, by H\"older and Jensen's lower bound for the denominator. We use Onofri's inequality $I\ge0$, with equality precisely for round metrics, and Aubin's improvement for centered measures. For references see Chang and Gui \cite{CG}. With $\int e^{2w}=1$ and $\int y e^{2w}=0$ for the position vector $y$, the centered inequality bounds $\alpha\int|\nabla w|^2+2\int w$ below for some $\alpha<1$. Thus $I\le B$ implies a uniform $H^1$ bound on $w$. The integral of (S.1) bounds $\|\nabla d\|_2$, and we normalize $\int d=0$.

\subsection{Stationary pairs}

\textbf{Lemma.} Suppose (S.1) holds, $\int e^{2w}=1$, and for $c,b\ge0$ not both zero,
\[
       (cJ'-b I')[\widetilde w-w]\le0
           \qquad\text{for all feasible }(\widetilde w,\widetilde d).
                                                                    \tag{S.2}
\]
Then $w$ is smooth and round, and $c=0$.

Write
\[
 P=c e^{2w}+b(e^{2w}-1+\Delta w),\qquad
 \mathcal A(h,k)=-\Delta(h+a k)-2x e^{2w}h-2a\nabla d\cdot\nabla k
\]
for the functional on the left and the linearization of (S.1), using $h\in H^1$, $k$ smooth. The positive measure $\mu=1-\Delta(w+a d)$ belongs to $H^{-1}$ and dominates both $\nu$ and $a|\nabla d|^2$. For $0\le\xi\le\mu$ integration on smooth functions satisfies $\int |h|\,d\xi\le\|\mu\|_{H^{-1}}\|h\|_{H^1}$. This gives a restriction $H^1\to L^1(\xi)$, preserving positivity and commuting with Lipschitz truncations by approximation. We regard positive densities as measures relative to normalized round area.

\subsection{Feasible first variations}

Let $\mathcal C$ be the cone in $H^{-1}$ of sums of a nonnegative distribution and a real multiple of $\nu$. We claim
\[
             \mathcal A(h,k)\in\mathcal C\quad\Longrightarrow\quad
                           \langle P,h\rangle\le0 .                    \tag{S.3}
\]
Indeed $\nu+t\mathcal A(h,k)\ge0$ for small $t>0$. Put $u=w+th$, $p_t=e^{2u}/\int e^{2u}$ and
\[
 E_t=a t^2|\nabla k|^2+x e^{2w}(e^{2th}-1-2th).
\]
This is nonnegative and $O(t^2)$ in $L^2$ by the exponential estimates. Solve $-\Delta l_t=E_t-p_t\int E_t$ with zero mean. Its $W^{2,2}$ norm and supremum are $O(t^2)$. Subtract a constant multiple of $t^2$ so that $l_t\le -C t^2$, with $C$ chosen large enough that
$x e^{2u}(1-e^{2l_t})\ge p_t\int E_t$
for all sufficiently small $t$. Then $(u+l_t,d+tk)$ satisfies (S.1). Dividing (S.2) by $t$ and passing to zero gives (S.3).

\subsection{An adjoint in the energy space}

There exists $z\in H^1$, nonnegative, with
\[
 \int z\,d\nu=0,\qquad
 \Delta z+2x e^{2w}z=P,\qquad
 \int(\nabla z-2z\nabla d)\cdot\nabla k=0
                    \quad(k\text{ smooth}).                          \tag{S.4}
\]
To see this, the range $R$ of $\mathcal A$ is closed of finite codimension. Indeed $h\mapsto\mathcal A(h,0)$ is Fredholm $H^1\to H^{-1}$ by compactness of the multiplication term (Rellich in $L^4$ and $e^{2w}\in L^2$). The $k$ terms enlarge this range by only finitely many directions. By (S.3),
\[
             \ell(\mathcal A(h,k))=-\langle P,h\rangle
\]
is well-defined and nonnegative on $R\cap\mathcal C$. It is continuous on $R$ by the bounded inverse on a complement of the kernel for the $h$ operator and by finite-dimensional extension.

The projection of $\mathcal C$ onto $H^{-1}/R$ is surjective. Indeed $e^{2w}$ is in $R$ by varying $h$ by a constant, while the projections of $e^{2w}\varphi$ with $\varphi$ smooth span this quotient, since their annihilator in $H^1$ is trivial. Adding large multiples of $e^{2w}$ gives the assertion. Thus $\ell$ extends continuously and nonnegatively on the cone to the whole space. Explicitly, adjoin one direction $y$ at a time, requiring
\[
 \sup_{r+y\in\mathcal C}(-\ell(r))
       \le \ell(y)\le
 \inf_{s-y\in\mathcal C}\ell(s)
\]
for $r,s$ in the current subspace. Both sets are nonempty and $r+s\in\mathcal C$, so the interval is nonempty. Duality gives $z$ and (S.4).

We justify testing the last equation of (S.4) with $d$ and $\log(z+\epsilon)$, $\epsilon>0$. Use symmetric smooth rotational averages $S_j$ tending strongly to the identity in $H^1$. The tests $S_jd$ have gradients uniformly bounded in $L^2(z\,d\omega)$ where $d\omega$ denotes normalized area, by
\[
       \int z|\nabla S_jd|^2\le\int S_j z\,|\nabla d|^2\le C
\]
using $\mu$. For the logarithm use $S_j\log(S_j z+\epsilon)$, which converge in $H^1$ and satisfy
\[
 \int z|\nabla S_j\log(S_jz+\epsilon)|^2
 \le\int (S_jz)\frac{|\nabla S_j z|^2}{(S_jz+\epsilon)^2}
 \le \epsilon^{-1}\int|\nabla z|^2 .
\]
In both cases the weighted gradients converge weakly, by the bound and strong unweighted convergence. This proves validity of the tests since $\int z|\nabla d|^2<\infty$. Letting $\epsilon\downarrow0$ by monotone and dominated convergence yields
\[
 \int_{\{z>0\}}\frac{|\nabla z|^2}{z}
 =2\int\nabla d\cdot\nabla z=4\int z|\nabla d|^2 .
\]
The gradient vanishes almost everywhere on $z=0$. Completing the square gives $\nabla z=2z\nabla d$, hence $z=D e^{2d}$ with $D\ge0$ by taking the weak derivative of $z e^{-2d}$. The product rule is valid by truncation and exponential integrability, since the factors belong to every finite power with derivatives in $L^p$ for $1<p<2$.

If $D=0$, (S.4) implies $c=0$ by integration and $1-\Delta w=e^{2w}$. Elliptic regularity gives smoothness and the metric is round. Otherwise $z$ is also strictly positive $\nu$-almost everywhere. Indeed truncate $d$ to $[-j,j]$ and clip $z$ between $D e^{-2j},D e^{2j}$. The identity between these truncations passes to their restrictions to $\nu$ by Lipschitz composition. Let $j$ tend to infinity. Thus $\nu=0$, and $c=2x\int e^{2w}z>0$.

\subsection{Regularity}

Eliminate $\Delta w$ from (S.1) and (S.4) to get
\[
 -\Delta(z+ab d)=ab|\nabla d|^2+G,\qquad
                  G=(2xz-c-b(1-x)) e^{2w}.
\]
Set $T(s)=\int_{-\infty}^s e^r\sqrt{2D e^{2r}+ab}\,dr$. Then
\[
             -\Delta T(d)=\frac{e^d}{\sqrt{2z+ab}}G .
\]
Indeed use a test function times $e^d/\sqrt{2z+ab}$ in the previous equation. This factor is bounded Lipschitz as a function of $d$, and its derivative times $2z+ab$ is $ab$ times itself. Approximation by uniformly bounded smooth functions in $H^1$ and almost everywhere justifies the test. The new gradient is in $L^2$ since $T'(d)\le C(1+z)$ and $2z\nabla d=\nabla z$. The right side lies in all finite powers. Thus $T(d)$ is Lipschitz and strictly positive since its reciprocal lies in every finite power, impossible at a zero of a Lipschitz function in dimension two. It follows that $d$ belongs to every finite $W^{2,p}$, then so does $w$ by (S.1), and bootstrapping gives smoothness.

\subsection{Rigidity for every diffusion coefficient}

We show $D>0$ is impossible. In this subsection derivatives and integrals use $g=e^{2w}\sigma$. Put $v=\sqrt z$. Then
\[
 K=x+a\Delta v/v,\qquad \Delta(v^2)+2xv^2=c+b(1-K).                   \tag{S.5}
\]
Define
\[
 B=ab/2,\quad A=B+v^2,\quad C=(c+b(1-x))/2+xB,
\]
\[
 h=v/A,\quad P_0=Cv/A-xv,\quad q=|\nabla v|^2 .
\]
Thus $\Delta v=P_0-hq$. Write $T=\nabla^2v-\frac12\Delta v\,g$, $u=B/A$ and
\[
 k=\frac{a-1}{2v}+\frac{3u}{4v}.
\]
Use a positive weight $W(v)$ with logarithmic derivative $h-2k$. From
$\operatorname{div} T=\frac12 d\Delta v+K\,dv$
and $dq=2T(\nabla v,\cdot)+\Delta v\,dv$, with primes denoting derivatives in $v$, one gets
\[
 W^{-1}\operatorname{div}(WT)=-2k T(\nabla v,\cdot)+(U+Zq)\,dv ,
\]
\[
 U=x+aP_0/v+(P_0'-hP_0)/2,\qquad
 Z=-ah/v+(h^2-h')/2 .
\]
Integrate the divergence of $W(T(\nabla v,\cdot)^\sharp-kq\nabla v)$. The result is
\[
 0=\int W\left[
 |T-2k(dv\otimes dv)^\circ|^2
 +xu q+
 \frac{u}{v^2}\left(\frac{a-1}{2}+\frac34(2-u)\right)q^2
 \right].                                                          \tag{S.6}
\]
Here the circle denotes the trace-free part. Indeed $U-2kP_0=xu$ and the coefficient of $q^2$ after completing the square is $Z-k'+hk$, using $|(dv\otimes dv)^\circ|^2=q^2/2$. Substitution of $u'=-2u(1-u)/v$ gives (S.6). For $b>0$ all terms are nonnegative and $xu>0$, so $v$ is constant.

If $b=0$, the square in (S.6) still vanishes. Let $\psi'(v)=v^{1-a}$, so $(\nabla^2\psi(v))^\circ=0$ and rotating its gradient by a right angle gives a Killing field. Also
\[
 dq=\left(C/v-xv+(a-2)q/v\right)\,dv .
\]
If $v$ is nonconstant with positive minimum $r$ and maximum $s$, integrating the derivative of $v^{2-a}q$ gives
\[
           C/x=\frac{\int_r^s t^{3-a}\,dt}{\int_r^s t^{1-a}\,dt}.
\]
At these extrema the infinitesimal rotation speeds are the absolute values of $\frac12 v^{-a}(C-xv^2)$. They are nonzero, of equal magnitude, since each determines the least positive period of the same flow. Indeed a time map fixing a point with identity derivative is the identity isometry. Consequently
\[
                C/x=\frac{r^{2-a}+s^{2-a}}{r^{-a}+s^{-a}} .
\]
These ratios are incompatible. Divide both by $rs$, and set $t=\frac12\log(s/r)>0$. The first ratio becomes
$\frac{\sinh((4-a)t)}{4-a}/\frac{\sinh((2-a)t)}{2-a}$
and the second becomes $\cosh((2-a)t)/\cosh(at)$. The first is strictly larger. Indeed the difference after multiplication by the positive factor
$\cosh(at)\sinh((2-a)t)/(2-a)$
is
\[
 \frac{(2-a)\sinh(4t)-2\sinh((4-2a)t)}
      {2(4-a)(2-a)}
 =\frac{2}{4-a}\left(\frac{\sinh(4t)}4-
            \frac{\sinh((4-2a)t)}{4-2a}\right).
\]
This is positive by strict increase of $\sinh(yt)/y$ for $y>0$ and evenness, with limits at zero arguments. At $a=4$ the limit is also strictly positive by the positive derivative at $y=4$.

Thus $v$ is constant in all cases. Equation (S.5) gives $K=x$, contradicting Gauss--Bonnet for $x<1$. This proves the lemma.

\section{Crossing the negative range}\label{sec:negative}

For $x\le0$ put $\mu=-x$. In a fixed conformal chart evolve by $\dot w=h$, where
\[
         (-\Delta+2\mu p)h=\Delta w+\mu(1-p),\qquad \int ph=0.         \tag{F.3}
\]
For $\mu>0$ the operator is invertible and the normalization follows by integration. At zero $h=-w+\langle w\rangle_p$. The normalized inverse is smooth through zero: project the equation onto functions of round mean zero and append the scalar normalization. At zero this gives an isomorphism and integration recovers the full equation for normalized data. This defines a locally smooth ordinary differential equation in $C^{k,\alpha}$ for $k\ge2$, $0<\alpha<1$, on the area constraint. By (F.1) and integration by parts,
\[
 \dot x\int p E=(1+\mu)\int E+a\int|\nabla e^d|^2>0.                 \tag{F.4}
\]

There is no escape before reaching zero. Put $D=\int|\nabla w|^2$, $m=\int w\le0$. Testing (F.3) by $h$ gives
\[
        \tfrac12\dot D=-\int|\nabla h|^2-2\mu\int p h^2+\mu\dot m .
\]
The term involving the mean has a useful sign on integration. For a time $T$ before reaching zero,
\[
 \int_0^T \mu\dot m=\mu(T)m(T)-\mu(0)m(0)
                      -\int_0^T\dot\mu\,m\le-\mu(0)m(0).
\]
Since $\dot\mu\le0$, integration yields $D(t)\le D(0)-2\mu(0)m(0)$. Onofri gives $m\ge-D/2$. Thus $w,d$ are bounded in $H^1$, and (F.4) gives $\dot x\ge c>0$ by Jensen and the exponential bounds. The equation tested by $h$ also bounds $h$ in $H^1$ since $\int ph=0$ and the uniform $L^2$ bound on $p$ give $\|h\|_{H^1}\le C\|\nabla h\|_2$ by Poincar\'e. Hence
\[
                  -\Delta(h+w)=\mu(1-p-2p h)
\]
bounds $h+w$ in $W^{2,q}$ for all finite $q>1$. Integrating $\dot w+w=h+w$ bounds $w$ first in $C^{1,\alpha}$, then in every higher norm by iterating the equation and Schauder estimates. The bounds also control $\dot w$ in these norms. This proves continuation and finite crossing time. For the smooth dependence assertion one can work first in a fixed $C^{2,\alpha}$ norm. The coefficients and the right side of the elliptic problem then vary smoothly in the corresponding spaces, and the derivative of the simple eigenvalue is given by (F.2). On a finite interval the bounds in every higher norm control the time derivative in that norm, so the limiting datum at a finite endpoint exists and is smooth. If $x$ were still negative there, local existence at the limiting datum would extend the interval. The crossing varies continuously with the starting metric, including when the negative part shrinks to zero, by (F.4) and local smooth dependence.

\section{Uniform ascent at the upper endpoint}\label{sec:positive}

Work henceforth with $0\le x\le1$ in centered charts with $I\le B$. For the normalized radial variation $h=-w+\langle w\rangle_p$, (F.1)--(F.2) give
\[
 \dot x\int pE
 =(1-x)\int E +a\int|\nabla e^d|^2
       +x\int(E-1)\{1-p+2p(w-\langle w\rangle_p)\}.                 \tag{F.5}
\]
To verify (F.5) start with (F.2). The eigenfunction equation implies
\[
 \int E\Delta w=\int E(1-xp)+a\int|\nabla e^d|^2.
\]
Split $1-xp=(1-x)+x(1-p)$ and add the contribution from $-2xph$. The braces have integral zero. All estimates in this section are uniform for fixed $B$ and $a$.

We claim that near $x=1$ the radial variation gives $\dot x\ge c_B(1-x)$ and $\dot I\le0$. Write $\delta=1-x$. Then $\|d\|_{H^1}=O(\sqrt\delta)$, and as $\delta\to0$ every weak limit of $w$ satisfies $1-\Delta w=e^{2w}$ by (F.1). Such a limit is smooth by the exponential bounds and elliptic regularity, hence centered round and zero. Consequently $w\to0$ and $p\to1$ in every finite $L^q$.

\subsection{Removing the conformal kernel}

The qualitative limit alone gives no rate compared with $\delta$. In particular it would not suffice for a relative lower bound on the speed of ascent in a neighborhood of a round metric. The quantitative estimate we need is
\[
                         \|w\|_8=O(\sqrt\delta).                      \tag{F.6}
\]
Indeed,
\[
 (-\Delta-2)(w+a d)
   =a|\nabla d|^2-\delta p+(p-1-2w)-2a d .
\]
The nonlinear remainder has $L^1$ norm at most $C\|w\|_2\|p-1\|_2=o(\|w\|_8)$ by the scalar exponential remainder estimate. The degree-one component of $w$ satisfies the same small bound by centering. On the complement of that component the inverse maps $L^1$ boundedly into $L^8$: by duality use the $W^{2,8/7}$ elliptic estimate and its embedding in $C^0$. More explicitly write $\Pi$ for orthogonal projection onto the degree-one harmonics. The identity $\int y(p-1)=0$ and boundedness of $y$ give
\[
 \|\Pi w\|_8\le C\|p-1-2w\|_1=o(\|w\|_8).
\]
To estimate the component orthogonal to this kernel take a test $\psi\in L^{8/7}$ and solve $(-\Delta-2)\phi=(1-\Pi)\psi$ with $\Pi\phi=0$. The continuous embedding mentioned above gives $\|\phi\|_\infty\le C\|\psi\|_{8/7}$. Pair the displayed equation for $w+ad$ with $\phi$. The $L^1$ size of $a|\nabla d|^2+\delta p$ is $2\delta$ and $\|d\|_8\le C\sqrt{\delta}$. We obtain
\[
 \|(1-\Pi)(w+ad)\|_8\le C(\delta+\sqrt\delta)+o(\|w\|_8).
\]
Absorption gives (F.6). Now
\[
 |1-p+2p w|\le C w^2(1+p),\qquad
 |\langle w\rangle_p|\le C\int w^2(1+p).
\]
The second bound follows by integrating the first. Thus the braces in (F.5) are $O(\delta)$ in $L^2$. Also $\|E-1\|_2=O(\sqrt\delta)$ by H\"older. This proves the asserted ascent in (F.5).

For the energy,
\[
                   \dot I=-\int|\nabla w|^2+\int(p-1)w.              \tag{F.7}
\]
Whenever $p\to1$ in $L^2$, the constant and degree-one components of $w$ are $o(\|w\|_2)$ by normalization, centering and the remainder bound above. The next spherical eigenvalue is $6$, so $\int|\nabla w|^2\ge(6-o(1))\|w\|_2^2$. Also
\[
  \left|\int(p-1-2w)w\right|\le C\|p-1\|_2\|w\|_4^2
                              =o(\|w\|_{H^1}^2).
\]
This proves the sign in (F.7), including the trivial zero case.

\subsection{The two other radial regions}

Two further radial regions will be useful. First, as $I\to0$, weak compactness and Onofri equality give the same limit $w=0$ and $p=1$, so (F.7) is nonpositive and (F.5) gives $\dot x\ge c_B(1-x)$ there as well. For the latter assertion use the preceding estimate near one and the vanishing of the braces in $L^2$ away from one. Second, near $x=0$, even without small $I$, (F.5) gives $\dot x\ge c_B>0$ since the braces and $E$ are bounded in $L^2$. There $|\dot I|\le C_B$ by (F.7).

\section{Moving the constraint in the interior}\label{sec:move}

For any compact interval $[l,u]\subset(0,1)$ and $0<\eta<B$, consider
\[
                     l\le x\le u,\qquad \eta\le I\le B.
\]
There is a finite selection of smooth functions $W$ such that one can always choose one for which
\[
        h=W-w-\langle W-w\rangle_p,\qquad
        \dot x\ge c>0,\qquad \dot I\le-c<0.                          \tag{F.8}
\]
We explain the precise input from the stationary pair lemma and the uniformity as $x$ varies. Call a pair $(W,D)$ feasible at $x$ if in distributions
\[
           1-\Delta(W+aD)\ge a|\nabla D|^2+x e^{2W}.                 \tag{F.9}
\]
By Section~\ref{sec:specstation}, at any normalized feasible $H^1$ pair $(w,d)$ for $0<x<1$, if $c_1,c_2\ge0$ are not both zero and
\[
  (c_1J'-c_2 I')[W-w]\le0\quad\text{for every feasible pair},
\]
then $w$ is round. Thus for $I(w)>0$ separation in the plane gives a smooth feasible target with $J'[W-w]>0$ and $-I'[W-w]>0$. This uses convexity of (F.9) and density by rotational smoothing.

Take the compact closure of the graph $(x,w,d,s=I(w))$ for our data in the product of the two scalar intervals and the weak $H^1$ balls. At limits, normalization and centering persist, (F.9) holds by weak lower semicontinuity against nonnegative tests, and $s\ge I(w)$. Use the continuous gains
\[
  \int p(W-w),\qquad
  2s-\int w-\int W-\int\nabla w\cdot\nabla W+\int p(W-w).
\]
These are $J'[W-w]$ and $-I'[W-w]+2(s-I(w))$. At a limiting round point $w=0$ choose $W=-\frac12\log x$, $D=0$, so both gains are positive by $s\ge\eta$. Else use the preceding separation. \textbf{Lower $W$ by a small constant} to retain both gains and ensure feasibility for all nearby $x$, since $x>0$. A finite cover now supplies common positive margins and finitely many fixed targets.

At actual smooth data the unnormalized segment from $(w,d)$ to $(W,D)$ is feasible. This gives lowest eigenvalue at least $x$ there by testing the positive supersolution $e^{d_t}$ against the ground state. Its scale-invariant eigenvalue is therefore at least $x\exp(2J(w_t))$, with equality initially. Differentiation gives $\dot x\ge 2xJ'[W-w]$ after area normalization too. Constants do not change $I$. This proves (F.8). Here area normalization matters even though $\lambda_1$ was bounded below before scaling. For a constant factor $c>0$ multiplying the metric one has $\lambda_1(cg)=c^{-1}\lambda_1(g)$ and $|S^2|_{cg}=c|S^2|_g$. Hence on the feasible segment the normalized spectral quantity is bounded below by a function which agrees at its initial point and whose derivative is twice the threshold times the area gain. In taking this derivative, $x$ on the right is held at its starting value. The selected segment itself need not be used beyond the computation of this derivative.

\subsection{Combining the ascent directions}

The choices can be blended smoothly by weighting each target by smooth nonnegative cutoffs supported where its two gains exceed half the common margin and $x$ is in its interval of feasibility, then dividing by their sum. Choose cutoffs positive on the covering sets, shrinking the margins or intervals in advance as needed. The first variations are linear in the velocity.

For any integer $B\ge3$ this gives a smooth choice of velocity on $I\le B$, $0\le x\le1$. Use the radial direction near one and at small $I$, and use it also for $0\le x\le\epsilon_B$. Blend with (F.8) by smooth cutoffs in $I,x$ inside overlaps, using the estimates of Section~\ref{sec:positive}. Arrange that the last radial cutoff vanishes for $x\ge2\epsilon_B$, with $2\epsilon_B$ inside the small-$x$ region. Then
\[
  \dot x\ge c'_B(1-x),\qquad
  \dot I\le M_B\,{\bf1}_{x\le2\epsilon_B}\dot x.                     \tag{F.10}
\]
Here $M_B$ can be fixed \textbf{before} shrinking $\epsilon_B$, using only the radial bounds near zero, since other directions there have nonpositive energy derivative. Take $2\epsilon_B M_B<1/4$. All velocities have the displayed form in (F.8), with $W$ in the convex hull of a finite smooth list including zero.

To make one continuous rule for all inputs, freeze weights at the \textbf{initial} energy of this nonnegative phase. For $j\le I_{\rm initial}\le j+1$, $j\ge0$ integral, interpolate the fields for $B=j+3,j+4$ with weights $j+1-I_{\rm initial}, I_{\rm initial}-j$. The combined $\dot x$ is positive off the round locus. In the second bound of (F.10) use the sum of the two coefficients $M_B{\bf1}_{x\le2\epsilon_B}$ times the combined $\dot x$, by positivity of each spectral derivative. Integration in $x$ costs less than $1/2$ in energy, so neither band bound can be reached. This also gives a uniform exponential upper bound on $1-x$ on bounded initial energy sets.

\section{Realizing the vector field}\label{sec:real}

Start the nonnegative phase in centered coordinates. Write $v$ for the log factor in these now fixed coordinates, and $\Phi$ for a moving M\"obius map starting at the identity. Set
\[
 w=v\circ\Phi+\omega_\Phi,\qquad \Phi^*\sigma=e^{2\omega_\Phi}\sigma.
\]
Choose $h$ from Section~\ref{sec:move} at $w$ and evolve by
\[
 \dot v=h\circ\Phi^{-1},\qquad \dot\Phi=D\Phi\,Z,\qquad
 Z=\nabla(b\cdot y),\qquad
 \left(\int(\mathrm{Id}-yy^\top)p\right)b=2\int y p h.              \tag{F.11}
\]
In fact $\dot p=2ph+\mathrm{div}(p Z)$, so both centering and total area are preserved. For the centering derivative, apply integration by parts to each component $y_i$ of the position vector, using $\nabla y_i\cdot\nabla y_j=\delta_{ij}-y_iy_j$. This gives
\[
 \frac{d}{dt}\int y p=2\int y p h-
 \left(\int (\mathrm{Id}-yy^\top)p\right)b.
\]
Also $\int ph=0$ by normalization. The chart terms leave $I,x$ unchanged. The matrix is uniformly positive on each bounded energy band by compactness of the densities in $L^1$ and positivity of every limiting density. Thus $b$ is bounded there.

This is a genuine ordinary differential equation without derivative loss. Indeed
\[
 \dot v+v=(W-\omega_\Phi-\langle W-w\rangle_p)\circ\Phi^{-1}.          \tag{F.12}
\]
After changing integration variables, the scalar weights in the selection of $W$ and in (F.11) involve only integrals of $v$, its first derivatives, exponentials, smooth functions depending on $\Phi$, and the intrinsic $x(v)$. In particular no differentiation of a moving composition of the unknown $v$ in the top norm is needed. These functions are smooth locally in $C^{k,\alpha}\times\mathrm{PSL}_2(\mathbb C)$ for fixed initial weights, $k\ge2$, and one may extend the cutoffs locally where their denominators are positive. Area can be normalized before evaluation off the constraint. This proves local existence, uniqueness and continuous dependence. The bounded Lie algebra velocity keeps $\Phi$ in a compact set for finite times, for example by the matrix differential equation of its lift. Equation (F.12), the bounded scalar mean and the finite smooth lists control every spatial norm of $v$ on finite intervals. They likewise bound its time derivative, so the solution continues for all time.

\subsection{Convergence in the fixed coordinates}

Eventually $W=0$ since $x\to1$ exponentially. In this region (F.6) and (F.11) give $|b|\le C\|w\|_8=O(e^{-ct})$ for some $c>0$. Thus $\Phi$ tends exponentially to a M\"obius map $\Phi_\infty$, by integration in the matrix group. Also $\langle w\rangle_p=O(e^{-ct})$. Equation (F.12) now gives exponential convergence in every smooth norm, possibly decreasing the rate, to
\[
                   v_\infty=-\omega_{\Phi_\infty}\circ\Phi_\infty^{-1}.
\]
To see this quantitatively, on a neighborhood of any given input only finitely many of the bands are used and a common finite time suffices for entry into the region $W=0$. Up to this time $\Phi$ remains in a common compact subset of the group. After it the integral of $|b|$ is uniformly bounded and its tail is exponentially small. For any fixed smooth norm the map $\Phi\mapsto-\omega_\Phi\circ\Phi^{-1}$ is Lipschitz on the resulting compact set in local group coordinates. Thus for some $c>0$ one has, with $e=v-v_\infty$,
\[
 \|\dot e+e\|_{C^k}\le C_k e^{-ct},
\]
where the exponential uses the natural base. Integrating the scalar linear equation for each derivative gives exponential convergence, with a possible decrease of the rate when $c=1$. All estimates here hold locally uniformly in the initial data, in each fixed norm. The limiting metric is round. In this last region the system is smooth autonomous and vanishes at the limiting state. Successive positive time derivatives therefore decay exponentially as well, by differentiation of the system. A round input stays fixed. A nonround one cannot reach a round metric in finite time by local uniqueness backwards at that equilibrium.

\subsection{The clock and the area form}

Concatenate the negative and nonnegative phases, pulling back to the initial sphere with the corresponding starting charts. Off the round input reparametrize by the strictly increasing value of $x$ to get the schedule in Theorem F. The inverse clock is continuous below the upper endpoint by strict monotonicity and continuous dependence, including at zero by Section~\ref{sec:negative}. At the upper endpoint for nonround inputs, every fixed finite time is eventually exceeded as the scheduled value approaches one. Locally uniform convergence proves continuity there. At a round initial metric, nearby trajectories stay uniformly close for all time by continuity on compact time intervals and locally uniform convergence of their tails. This proves continuity also at those inputs.

For the individual smooth version use the original time on each phase with positive initial speed on the first phase. Flatten the clocks at a joining point by smooth increasing reparametrizations flat to infinite order on both sides there. Near a chosen finite end time $s_0<1$ take the last clock to be $1/(s_0-s)$ up to a constant. Exponential decay of all derivatives gives smooth extension by the terminal metric. Equations (F.4), (F.5), (F.8) and (F.10) give strictly positive initial gain for a nonround metric. Compactness away from zero gives the stated linear lower bound.

Finally restore the original total area. Correct each output by Moser's volume theorem \cite{MoserVol}, interpolating between the initial and output area forms and taking a fixed Hodge primitive of their difference in the flow equation. This choice is continuous in the two forms, smooth along smooth paths and the identity for equal forms. Pullback leaves the spectrum unchanged. In detail let $\omega_0$ be the original area form and $\omega_1$ the current output area form on the original sphere. With a fixed smooth background metric take a linear continuous choice of $\xi$ satisfying $d\xi=\omega_1-\omega_0$. The harmonic component of the difference vanishes since its integral is zero, so Hodge inversion gives such a choice. Define $\omega_\theta=(1-\theta)\omega_0+\theta\omega_1$ and solve
\[
 \iota_{Z_\theta}\omega_\theta=-\xi .
\]
The derivative of the pullback of $\omega_\theta$ by the flow of $Z_\theta$ vanishes, by Cartan's formula. Use the time-one map separately at each output of the original deformation. This does not require differentiability of the spectral clock in its endpoint parameters.

The full space, also with either area prescription, is contractible by linear interpolation and the required constant or pointwise rescaling. Its round retract is therefore contractible. Restricting the deformation proves the remaining assertions.

\subsection{Further consequences for the spectral spaces}

\begin{corollary}
For a fixed area form on the sphere and $-\infty<l\le u<1$, the space of metrics with $l\le x\le u$ strongly deformation retracts onto its level $x=u$. The same is true at fixed total area or with no area constraint. Every real level below one is nonempty under each of these prescriptions.
\end{corollary}

\begin{proof}
For the first assertion, run the deformation of Theorem F up to time
\[
 t\,\frac{u-x(g)}{1-x(g)},\qquad 0\le t\le1 .
\]
This time is continuous on the entire band. The new eigenvalue is $(1-t)x(g)+tu$ and the path fixes the top level. For nonemptiness take a nonconstant smooth function $h$ on the unit sphere supported in a proper coordinate disc. Choose a smooth $v$ supported in a smaller region where $\Delta h>0$, and assume $v$ is nonzero. Such a region exists since $\Delta h$ has mean zero and is not identically zero. A direct test with $v$ at $g=e^{2s h}\sigma$ gives
\[
 x(g)\le \frac{\int e^{2s h}}{\int e^{2s h}v^2}
         \int\big(a|\nabla v|^2+(1-s\Delta h)v^2\big).
\]
The last integral tends linearly to $-\infty$ as $s\to+\infty$. The positive ratio is bounded below by $\|v\|_\infty^{-2}$. Thus $x$ is unbounded below. Rescale the area and use the area-form correction above as required, without changing $x$. Theorem F from a metric with sufficiently negative $x$ supplies every requested level.
\end{proof}

The same reparametrization maps any continuous family whose normalized eigenvalues lie strictly below one to a family with a prescribed higher continuous eigenvalue. More precisely, for metrics $g_z$ and prescribed $x(g_z)\le u_z\le1$, use the ratio in the proof with $u_z$ replacing $u$. At a round member define the output to be the original metric. This remains continuous there by joint continuity of the deformation and compactness of the time interval, since every time map fixes that member.

\section{Hyperbolic extensions at the closed threshold}\label{sec:hyp}

Here is a consequence for negative cosmological constant. Compare the extension constructions of Cabrera Pacheco, Cederbaum and McCormick \cite{CCM} and Cabrera Pacheco, Cederbaum, Gehring and Pe\~nuela Diaz \cite{CCGP}. We use a constant prescribed normal electric field on the initial surface.

\textbf{Theorem G.} Let $\gamma$ be a smooth metric on $S^2$ of area $4\pi r_0^2$, and let $\kappa>0$, $Q\in\mathbb R$ satisfy
\[
 \lambda_1(-\Delta_\gamma+K_\gamma)+3\kappa\ge Q^2/r_0^4,\qquad
 Q^2<r_0^2+3\kappa r_0^4.                                          \tag{F.13}
\]
For every
\[
                 m>P(r_0),\qquad
 P(r)=\tfrac12(r+\kappa r^3+Q^2/r)
\]
there is a smooth complete exterior on $[0,\infty)\times S^2$ with induced boundary metric $\gamma$, totally geodesic strictly outer minimizing boundary, no other closed minimal surfaces, and
\[
 \mathrm{div}_G E=0,\qquad R_G+6\kappa\ge2|E|_G^2,\qquad
                    E|_{\partial}=(Q/r_0^2)\nu .
\]
Here $\nu$ points toward infinity. The end is exactly the spatial Reissner--Nordstr\"om--anti-de Sitter metric of mass parameter $m$, charge $Q$ and sectional curvature limit $-\kappa$, with radial field. The first inequality in (F.13) may be an equality, even when the initial curvature eigenvalue is negative. The construction gives an upper bound for the mass infimum, without asserting a general hyperbolic Penrose lower bound.

Alternatively, prescribe any smooth second fundamental form $B$ with strictly positive trace and any smooth tangential field $T$ at the boundary, replacing the two boundary conditions by $\mathrm{II}=B$ and $E|_\partial=(Q/r_0^2)\nu+T$. In this case the second inequality in (F.13) may also be weakened to $\le$.

\textbf{Proof.} First take (F.13) as written. Use the smooth path of Theorem F for $a=1$ with parameter $t^2$, $0\le t\le1$, or the constant path for round data. Then $\dot\gamma_t=O(t)$, the area form is fixed, and
\[
         \lambda_t+3\kappa-Q^2/r_0^4\ge c t^2,\qquad
         \lambda_t=\lambda_1(-\Delta_{\gamma_t}+K_{\gamma_t})
\]
by (F.13). Let $u_t$ be the smooth family of positive first eigenfunctions of mean square one. Set $U=L u_t$ and
\[
 G=U^2dt^2+\eta\gamma_t,\quad \eta=1+\epsilon t^4,\qquad
 E=\frac{Q}{r_0^2\eta}\,\nu,\quad \nu=U^{-1}\partial_t,
\]
with $0<\epsilon<1$. The volume density gives divergence zero. The mean curvature is $\mathcal H=\dot\eta/(U\eta)$, and the scalar identity is
\[
 \tfrac12R_G=K_{\eta\gamma_t}-U^{-1}\Delta_{\eta\gamma_t}U
        -\tfrac12(\mathcal H^2+|\mathrm{II}|^2)-U^{-1}\partial_t\mathcal H .
\]
Consequently
\[
 \tfrac12 R_G+3\kappa-|E|^2
 \ \ge\ \frac{ct^2}{\eta}
      +3\kappa(1-\eta^{-1})
      +\frac{Q^2}{r_0^4}(\eta^{-1}-\eta^{-2})-C t^2/L^2.             \tag{F.14}
\]
Indeed $\mathrm{II}=O(t/L)$ and $\partial_t\mathcal H=O(t^2/L)$. The same estimates hold on replacing $\eta$ by $\eta+\zeta$ for any constant $0\le\zeta\le1$. Choose $L$ large, so the inequality is strict away from zero. For the minimal version keep $\zeta=0$. Both the metric derivative and the second fundamental form vanish at zero.

For the alternative boundary conditions apply the short collar of Section~\ref{sec:short}. Its comparison applies unchanged with the additive constant $3\kappa$. Explicitly, with $P_0=U(0,\cdot)\operatorname{tr}_\gamma B>0$, it replaces the initial factor by
\[
             1+\epsilon t^4+\delta b(P_0t/\delta)
\]
where $b(0)=0$, $b'(0)=1$, $b'\ge0$, $b''\le-b'$ and $b=b_\infty>0$ from argument one on. The accompanying trace-free variation and divergence-free field correction there use the constant flux profile $Q/r_0^2$ and zero baseline tangent field. They are supported where $P_0t/\delta<1$, and give exactly $B,T$. The comparison is with (F.14) for $\zeta=\delta b_\infty$ after $L$ is fixed. The mean curvature is strictly positive. If $Q^2=r_0^2+3\kappa r_0^4$, the constant test in the first bound of (F.13) forces roundness. Use the constant path and $\epsilon=\delta$. For the shifted baseline the error in (F.14) is then $O(\delta/L^2)$ since only the factor varies, whereas $3\kappa(1-\eta^{-1})$ for the shifted factor is bounded below by a positive multiple of $\delta$. Thus the comparison again applies for large fixed $L$ and small $\delta$.

Near one the collar is spherical with $r=r_0\sqrt{1+\zeta+\epsilon t^4}$, arclength $s=Lt$ and speed $v=dr/ds>0$. Write
\[
       M(r)=P(r)-rv^2/2,\qquad
       G=\frac{dr^2}{1+\kappa r^2-2M(r)/r+Q^2/r^2}+r^2\sigma .
\]
Keep $E=Q\nu/r^2$. Here $\tfrac12 R_G+3\kappa-|E|^2=2M'(r)/r^2$, by the warped product scalar formula. Thus $M'>0$ near the interface, and $M'<P'$ since $d^2r/ds^2>0$. Moreover $P'>0$ for all $r>r_0$. At the interface $M<P$ and $M\to P(r_0)$ as $\epsilon,\zeta\to0$. Continue the formula briefly and smoothly cut $M'$ to zero by a nonnegative cutoff bounded by one on a sufficiently short interval so that $M<P$ persists and the resulting constant is below $m$. This is possible by first taking the small parameters sufficiently small. Add a smooth nonnegative bump to $M'$ of the remaining integral where $P>m$. This gives the required exact end.

The slices have positive mean curvature away from the boundary, precluding other closed minimal surfaces by the maximum principle. The initial area form pulled back by product projection has comass one at the boundary and strictly less elsewhere by area expansion, also in the modified collar. It calibrates the boundary against every distinct enclosing surface. This proves the theorem.

\clearpage
\markboth{References}{}
\phantomsection
\end{document}